\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,booktabs}
\usepackage[margin=29mm,top=27mm,bottom=27mm,headheight=14pt,headsep=11pt,footskip=27pt]{geometry}
\usepackage{fancyhdr,xcolor,tikz}
\definecolor{ink}{HTML}{1D4560}
\definecolor{quiet}{HTML}{4F606A}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
  pdfauthor={Saman Farhat},pdftitle={Maximin shares can require arbitrarily many extra copies},
  pdfsubject={Maximin shares, resource augmentation and ordinal guarantees}]{hyperref}
\newcommand{\logs}{\log_2^{*}}
\newcommand{\cost}{\operatorname{cost}}
\newcommand{\refdoi}[2]{\href{https://doi.org/#1}{\emph{#2}}}
\newcommand{\preprint}[2]{\href{https://arxiv.org/abs/#1}{\emph{#2}}}
\newcommand{\lhtext}[1]{{\normalfont\small\sffamily\color{quiet}#1}}
\fancypagestyle{opening}{\fancyhead{}}
\theoremstyle{definition}
\newtheorem{lemma}{Lemma}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}{Corollary}
\newtheorem{proposition}{Proposition}
\newif\ifprices
\pricestrue
\newif\ifcomparison
\comparisontrue

\definecolor{accent}{HTML}{9A481C}
\newcommand{\running}[1]{\fancyfoot[L]{\lhtext{#1}}}
\newcommand{\figline}[2]{\par\smallskip\refstepcounter{figure}\label{#1}%
\begin{minipage}{.975\linewidth}\small\textbf{Figure~\thefigure.} #2\end{minipage}\par}
\tikzset{edge/.style={line width=.68pt,draw=quiet},
active/.style={line width=1.15pt,draw=ink},
vertex/.style={circle,draw=ink,fill=white,inner sep=0pt,minimum size=5.4pt},
marknode/.style={circle,draw=ink,fill=ink,double=white,double distance=1.4pt,inner sep=0pt,minimum size=6pt}}
\newcommand{\opp}{\bar s}
\newcommand{\oth}{\bar{\imath}}
\newcommand{\topic}[1]{\par\smallskip\noindent\textbf{#1}\enspace}
\newcommand{\rowstyle}{\renewcommand{\arraystretch}{1.16}}

\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage{unified-manuscript}
\AtBeginDocument{\setlength{\headwidth}{\textwidth}}
\renewcommand{\sfManuscriptRunningTitle}{Maximin shares can require arbitrarily many extra copies}
\renewcommand{\sfDisclosureText}{AI tools assisted in preparing this manuscript. The author takes responsibility for its content.}
\AtBeginDocument{\hypersetup{pdftitle={Maximin shares can require arbitrarily many extra copies},pdfauthor={Saman Farhat}}}
\begin{document}
\sfManuscriptTitle{Maximin shares can require arbitrarily many extra copies}{Saman Farhat}

\begin{abstract}
An agent's maximin share is the most they can guarantee by
dividing the goods into one bundle per agent and choosing last.
For \(n\) agents with nonnegative additive valuations, meeting all
these shares can require \(\Omega(\logs n)\) extra copies of
indivisible goods, where \(\logs\) is the iterated logarithm.
This holds even if the same good may go to any number of agents.
For every sufficiently large \(n\), we give examples with \(3n\)
goods and two nearly equal groups, each with a common valuation.
Both groups rank the goods alike, allowing ties, and value each
good arbitrarily close to \(1/3\). Each can form \(n\) triples worth
one apiece. We adapt two trees from OpenAI's work on packing
items into bins of fixed capacity. With too few copies, more
triples would need recipients from one group than it has agents.
If every agent can attain their share by dividing into triples,
we prove directly that \(O(\log n)\) extra copies suffice, at most
one per good. For every fixed integer
\(h\ge1\), we also give examples where no disjoint allocation meets
the shares computed with \(n+h\) bundles.
\end{abstract}

\section{Introduction}

Suppose all but one of the people dividing a collection of goods
agree on the value of every good. Let one of those who agree
divide the goods, and let the dissenter choose first. What can
each person count on receiving? How much changes if the two
groups are nearly equal in size?

Let \(N=\{1,\ldots,n\}\) be a set of \(n\ge2\) agents and \(M\) a set
of \(m\) indivisible goods. A bundle is a subset of \(M\). We assume
nonnegative \emph{additive} values, so agent \(a\) values a bundle
\(B\) at \(u_a(B)=\sum_{g\in B}u_a(g)\). A divider who chooses
last can guarantee the value of the least valuable bundle.
The largest such guarantee is the \emph{maximin share} (MMS),
\[
  \mu_a=\max_{M=B_1\sqcup\cdots\sqcup B_n}\ \min_{1\le j\le n}u_a(B_j).
\]
A partition consists of disjoint, possibly empty bundles.
A maximizing partition is an \emph{MMS partition}. An \emph{MMS
allocation} gives each agent \(a\) a bundle \(A_a\) worth at least
\(\mu_a\). Without copies these bundles must be disjoint.

In the opening example the \(n-1\) agents use their common MMS
partition. The dissenter \(a\) takes a favorite bundle, worth at
least the average \(u_a(M)/n\ge\mu_a\)~\cite[Proposition~13]{bl}.
If several agents dissent, they may all want the same bundle.
Even rearranging all the goods can fail. Procaccia and Wang~\cite[Theorem~2.1 and Section~1.4]{pw}
gave counterexamples for every \(n\ge3\) and asked whether
everyone could receive the share computed with \(n+1\) bundles.

Another possibility is \emph{resource augmentation}. Keep the
shares fixed and supply extra copies of goods. Budish introduced
MMS for course allocation~\cite[Definition~2]{budish}, where enrollment
could exceed capacity~\cite[Section~III.C]{budish}. As Akrami,
Eden, Feldman, Fiat and Gal-Tzur~\cite[Section~1.1]{akramioriginal}
observed, this implicitly allowed copies. They asked whether one
extra copy in total would suffice~\cite[Sections~1.1 and~1.3]{akramioriginal}.
We rule out any fixed number of copies or extra bundles, even
for two groups.

\clearpage

\subsection{What one copy can do}\label{sec:example}

Both remedies work in the same small example. Ezra and
Garbuz~\cite[Theorem~2 and Section~3]{eg} consider four agents
and eleven goods \(a\) through \(k\). Two agents use each row.
\[
\begin{array}{c@{\quad}rrrrrrrrrrr}
\toprule
 &a&b&c&d&e&f&g&h&i&j&k\\
\midrule
v_1 & 1&17&3&10&1&10&7&7&7&3&18\\
v_2 & 1&14&5&10&1&9&6&7&7&5&19\\
\bottomrule
\end{array}
\]
Write \(abc\) for \(\{a,b,c\}\), and similarly for the other bundles.
In each of the following partitions, all four bundles are worth
\(21\) under the valuation indicated.
\[
 \begin{array}{c@{\qquad}cccc}
   v_1 & abc & def & ghi & jk\\
   v_2 & dgj & aek & bh  & cfi .
 \end{array}
\]
Since each row totals \(84\), the average \(84/4=21\) proves that
these partitions are optimal. Now use just the first partition,
giving its first two bundles to the agents with valuation \(v_1\)
and its last two to the agents with valuation \(v_2\). We get
\[
        v_1(abc)=21,\quad v_1(def)=21,\quad
        v_2(ghi)=20,\quad v_2(jk)=24 .
\]
Only the holder of \(ghi\) falls short, by one. The holder of
\(jk\) has three to spare, but even the cheaper good \(j\) is
worth five. Could we do better by starting over? Ezra and Garbuz
showed that every disjoint allocation leaves someone with at
most \(20\).

\textbf{Copying a good.}
Leave \(a\) in \(abc\) and give the holder of \(ghi\) a copy.
That agent values \(a\) at one, exactly the shortfall.

In general we may give a good to several agents, but each can
receive it at most once. If \(k_g\) agents receive \(g\), one
can use the original and the others need copies. Thus the cost
of \(A=(A_a)_{a\in N}\) is~\cite[Definition~2.5]{akrami}
\[
  \cost(A)=\sum_{g\in M}\max\{0,k_g-1\}.
\]
We always compute the shares on the original goods.

\textbf{Dividing into more bundles.}
Remove the copy. If the same four agents compute their shares
using five bundles, integrality gives an upper bound of
\(\lfloor84/5\rfloor=16\). Both groups attain it. The first uses
\(b,k,dcj,fg,hiae\) and the second \(k,bae,dg,fh,cij\).
The original allocation giving \(21,21,20,24\) already meets
these lower targets.

For any integer \(r\ge n\), define agent \(a\)'s
\emph{1-out-of-\(r\) maximin share} by
\[
 \mu_a^{(r)}
  =\max_{M=B_1\sqcup\cdots\sqcup B_r}\ \min_{1\le j\le r}u_a(B_j).
\]
We still have \(n\) recipients. Merging two bundles cannot lower
the minimum, so \(\mu_a^{(r+1)}\le\mu_a^{(r)}\) and
\(\mu_a^{(n)}=\mu_a\).

The guarantee is \emph{ordinal}~\cite[Section~1]{hss}. To test
whether \(B\) falls short, ask whether \(a\) can divide \(M\) into
\(r\) bundles all strictly preferred to \(B\). This test needs
only the ranking of bundles.

\clearpage
\subsection{Why triples matter}

A \emph{triple} is a bundle of three goods. If each good is worth
nearly a third, we can give everyone nearly one simply by handing
out triples. How many copies can it take to reach one exactly?
Write \(\logs n\) for the number of applications of \(\log_2\)
needed to bring \(n\) down to one or less.

\begin{theorem}\label{thm:main}
For every \(\varepsilon>0\) and every integer \(n\) with \(\logs n\ge6\),
there is an instance with \(n\) agents and \(3n\) goods. The agents form
two groups of sizes \(\lfloor n/2\rfloor\) and \(\lceil n/2\rceil\),
with additive valuations \(v_1\) and \(v_2\), respectively.
Both valuations give each good a positive rational value within
\(\varepsilon\) of \(1/3\). For each \(i=1,2\), the goods admit a
partition \(\Pi_i\) into \(n\) triples worth exactly one each under
\(v_i\). Everyone's MMS is one. Every MMS allocation uses at least
\[
                    \frac{\logs n-3}{444}
\]
extra copies, even if we may copy the same good for different agents
as often as needed.
\end{theorem}

The average \(v_i(M)/n=1\) shows that neither group can do better
as divider. To prove the copy bound we must also control the
triples that occur in \emph{neither} partition. Section~\ref{sec:plan}
explains how, and Sections~\ref{sec:lists}--\ref{sec:size} give
the proof.

\textbf{How many agents fall short?}
In a disjoint allocation, replace each bundle worth less than one
to its recipient by a triple from that agent's partition.
Copy any goods already in use, repeatedly if necessary. All other
bundles stay intact. If \(k\) agents fell short, at most \(3k\)
copies now suffice. By Theorem~\ref{thm:main},
\begin{equation}\label{eq:people}
  3k\ge \frac{\logs n-3}{444},
  \qquad\text{so}\qquad k\ge\frac{\logs n-3}{1332}.
\end{equation}

\textbf{Why start with more agents?}
For \(\varepsilon<1/15\), a partition of \(3n\) goods into \(n+1\)
bundles has a bundle of at most two goods, worth less than \(4/5\).
Every triple beats \(4/5\), so any division into triples meets
these new shares. To keep the target at one, start with \(n+1\)
agents and \(3(n+1)\) goods, then remove one agent but keep the
goods. The same argument works for more removals.

\begin{corollary}\label{cor:ordinal}
Fix \(\varepsilon>0\). Let \(n\ge2\) and \(h\ge0\) be integers and put
\(r=n+h\). If \(\logs r\ge6\) and \(1332h<\logs r-3\), there are
\(n\) agents and \(3r\) goods for which no disjoint allocation gives
each agent the \(1\)-out-of-\(r\) share. The agents form two groups of sizes
\(\lfloor n/2\rfloor\) and \(\lceil n/2\rceil\). Each group has a common
additive valuation that gives every good a positive rational value
within \(\varepsilon\) of \(1/3\). Every agent's \(1\)-out-of-\(r\)
share is one.
\end{corollary}

\begin{proof}
Keep any \(n\) of the \(r\) agents in Theorem~\ref{thm:main} and
all the goods. Their \(r\)-bundle shares are still one. If \(c\)
copies suffice for them, restore the \(h\) absent agents and give
each a triple from their own partition. This serves all \(r\)
agents with at most \(c+3h\) copies. Hence
\begin{equation}\label{eq:both}
                    c+3h\ge\frac{\logs r-3}{444}.
\end{equation}
Since \(1332h<\logs r-3\), inequality~\eqref{eq:both} forces
\(c>0\) for \emph{every} choice of recipients. In particular we
can keep \(\lfloor n/2\rfloor\) agents from the first group and
\(\lceil n/2\rceil\) from the second.
\end{proof}

For each fixed \(h\) the hypotheses hold for all sufficiently
large \(n\). Taking \(h=1\) answers Procaccia and Wang's question.
Even \(h=\lfloor(\logs n-4)/1332\rfloor\) works for large \(n\),
since \(1332h\le\logs n-4<\logs(n+h)-3\).

\clearpage
\fancyfoot[L]{\lhtext{Related work}}
\section{Related work and examples}\label{sec:related}
\subsection{What can everyone receive without copies?}

If all agents shared \(a\)'s values, the highest utility we
could give everyone would be \(\mu_a\). This is the unanimity
welfare function of Moulin~\cite{moulin92} applied to indivisible
goods. See also his earlier work on fair allocation~\cite{moulin90}.
Hill's partition theorem~\cite{hill} gives a lower bound in terms
of \(n\), total value and the largest item value.

\textbf{Few goods.}
What is the smallest number of goods in a counterexample?
Kurokawa, Procaccia and Wang~\cite[Theorem~2.1]{kpw} gave examples
with at most \(3n+4\) goods. For three and four agents we know
the answer exactly. Feige, Sapir and Tauber~\cite[Theorem~2]{fst}
proved existence for \(m\le n+5\), which covers eight goods when
\(n=3\). With nine goods their sharp example leaves some agent at
most \(39/40\) of their share in every allocation~\cite[Theorems~1 and~3]{fst}.
For \(n\ne3\), Hummel~\cite[Theorem~2]{hummel} proved existence for
\(m\le n+6\). This covers ten goods for four agents. The example in
Section~\ref{sec:example} uses eleven.

Feige~\cite[Theorem~1]{few} proved that for some constant \(c>0\)
and all sufficiently large \(n\), every instance with at most
\(n+c\log n\) goods admits an MMS allocation.
Ezra and Garbuz~\cite[Theorem~1]{eg} gave counterexamples with
\(n+O(\log n)\) goods. Thus the smallest number of goods in a
counterexample is \(n+\Theta(\log n)\).

\textbf{Two valuations or two values?}
Feige, Sapir and Tauber~\cite[proof of Theorem~14]{fst} gave
counterexamples with two nearly equal groups, each using a single
valuation. Each valuation may assign many different values to goods.
If instead each agent uses at most two values, an MMS allocation
always exists, even when the pair of values varies from agent to
agent~\cite[Theorem~1]{zhang}.

\textbf{A fraction of each share.}
In Section~\ref{sec:example}, the largest fraction of their shares
that all four agents could receive was \(20/21\). For
\(0\le\alpha\le1\), call an allocation \(\alpha\)-MMS if each \(a\)
receives at least \(\alpha\mu_a\). How large can we take \(\alpha\)
uniformly over instances?

Procaccia and Wang~\cite[Theorem~3.1]{pw} proved a \(2/3\) guarantee.
Ghodsi et al.~\cite{ghodsi} raised it to \(3/4\).
Garg and Taki~\cite{gt} and Akrami et al.~\cite{agst} improved on
\(3/4\) by amounts tending to zero with \(n\). Akrami and
Garg~\cite{ag} obtained the uniform bound \(3/4+3/3836\).
Heidari et al.~\cite{heidari} reached \(10/13\), and Huang and
Zhou~\cite[Theorem~8.1]{hz} gave a strongly polynomial algorithm for
\(7/9\). Its arithmetic operation count is polynomial in \(n,m\) alone.
Two restrictions give larger guarantees. Shahkar and
Garg~\cite{sg} obtain \(4/5\) for two valuations, and Feige and
Norkin~\cite[Theorem~12]{fn} obtain \(11/12\) for three agents
with arbitrary additive valuations.

\textbf{Many agents.}
Allowing the guarantee to depend on \(n\) changes the picture.
Feige and Grinberg~\cite[Theorem~1.2]{fglimit} and, independently,
Lin et al.~\cite[Theorem~3.1]{lin} proved that for every fixed
\(0<\gamma<1\), all sufficiently large \(n\) admit a
\((1-\gamma)\)-MMS allocation for any number of goods.

How small can the relative loss \(\gamma\) be? Ezra and
Garbuz~\cite[Theorem~1]{eg} gave examples forcing a loss of
\(\Omega(1/\log^2 n)\). For every sufficiently large \(n\), Feige
and Grinberg~\cite[Theorem~1.1]{shortfall} force a loss of at least
a constant times \(1/\log n\). We compare the cost of closing these
shortfalls in Section~\ref{sec:close}.

\textbf{A guarantee after other agents choose.}
Suppose \(k\) other agents have chosen disjoint bundles, each
worth less than \(t\) to \(a\). Can \(a\) still divide what remains
into \(n-k\) bundles worth at least \(t\) apiece? The largest \(t\)
for which the answer is yes for every \(0\le k<n\) and every such
choice is \(a\)'s \emph{residual maximin share}. Taking \(k=0\)
gives \(t\le\mu_a\). Feige~\cite[Definition~1 and Observation~3]{rmms}
showed that all agents can receive their residual shares together.

\clearpage
\subsection{Copy bounds for exact and approximate shares}\label{sec:bounds}

\textbf{Exact shares with additive valuations.}
Barman, Rammohan and Sethia~\cite[Theorem~3.9]{brs} showed that one
extra copy \emph{per good} suffices. How many goods must we copy?
Akrami et al.~\cite[Section~1.2]{akrami} asked whether one would do.
Each bound below allows at most one extra copy of any good.

\begin{center}
\small
\renewcommand{\arraystretch}{1.32}
\begin{tabular}{@{}ll@{}}
\toprule
Sufficient number of extra copies & Source\\
\midrule
\(n-2\) & Akrami et al.~\cite[Theorem~3.6]{akrami}\\
\(\lfloor m/3\rfloor(1+o(1))\) & Akrami et al.~\cite[Corollary~3.12]{akrami}\\
\(O\bigl(m\sqrt{(\log n)/n}\bigr)\) & Ezra and Garbuz~\cite[Corollary~6.1]{ezra}\\
\(n-3\) for \(n\ge4\) & Ma and Wu~\cite[Theorem~A.1]{ma}\\
\(O(m\log^2 n/n)\) & Feige and Grinberg~\cite[Corollary~6.2]{fg}\\
\bottomrule
\end{tabular}
\end{center}
The first and fourth rows give one copy for three and four agents,
respectively. For \(m=3n\) the last row gives \(O(\log^2 n)\)
copies, whereas for \(m=n^2\) the bound \(n-3\) is smaller.

The bounds involving \(m\) use an argument of Akrami
et al.~\cite[Lemma~3.10]{akrami}. Say we \emph{serve} an agent if
we give them at least their share. Suppose we can serve \emph{any}
\(k\) agents without copies, where \(n/2\le k<n\). Serve \(k\)
agents and keep the \(n-k\) smallest bundles, measuring size by the
number of goods. By averaging they use at most \(m(n-k)/k\) goods.
Now serve the \(k\) agents who have no bundle, using all of \(M\)
again. The two allocations overlap only on goods we kept, and
each such good needs at most one extra copy.

For example, the bound \(4\lceil n/3\rceil\) in
Section~\ref{sec:ordinal} lets any six of eight agents receive their
eight-bundle shares. Keep the two smallest bundles, which use at
most \(m/3\) goods. The next six recipients are the two we passed
over and the four who returned their bundles. We learn the names
of those four only after making the first allocation.

\textbf{What if we can choose whom to serve?}
The converse argument gives us less control over the names.
If \(c\) copies suffice, at least \(n-c\) agents can receive their
shares without copies~\cite[Section~1.1]{akrami}. For each good in
use choose one recipient to keep it. Discard every bundle that
would lose a good. We discard at most one bundle per extra copy,
and the surviving bundles are disjoint. An ordinal guarantee lets
us prescribe the recipients in advance (Section~\ref{sec:subset}).

Let \(k_{\min}\) be the fewest agents who fall short in a disjoint
allocation and \(c_{\min}\) the fewest extra copies needed to meet
all shares. We have just proved \(k_{\min}\le c_{\min}\). If each
agent can name a triple worth at least their share, replacing the
deficient bundles as in~\eqref{eq:people} gives the other inequality,
\[
                    k_{\min}\le c_{\min}\le3k_{\min}.
\]
For this upper bound we may need to copy a good more than once.

\textbf{A fraction of each share.}
For additive valuations, Akrami et al.~\cite[Theorems~4.2 and~4.3]{akrami}
guarantee \(6/7\) of each share with \(\lfloor n/2\rfloor\) copies,
and \(4/5\) with \(\lfloor n/3\rfloor\) copies for \(n>5\). Again,
each good is copied at most once.

For a \emph{subadditive} valuation \(u\), we have
\(u(B\cup C)\le u(B)+u(C)\) for all bundles \(B,C\).
Seddighin and Seddighin~\cite{ss} give everyone half their MMS
while assigning each good to \(O(\log\log n)\) agents. They then
use the overlapping bundles to construct disjoint ones. Feige's
improvement to this step~\cite[Corollary~6]{multi} guarantees
an \(\Omega(1/\log\log n)\) fraction without copies.

\clearpage
\subsection{How many bundles should the divider make?}\label{sec:ordinal}

Give \(n\) goods value one apiece and a last good value \(x\in[0,1]\).
With \(n\) bundles, we can put one unit good in each, and some
bundle must be empty or a singleton. With \(n+1\), separating
the goods is optimal. Thus
\[
                  \mu_a^{(n)}=1,\qquad \mu_a^{(n+1)}=x.
\]
One more bundle can cost nothing or the entire share. Ezra and
Garbuz~\cite[Section~1.3]{ezra} illustrate the latter with just
the \(n\) unit goods.

\textbf{Where \(n+1\) came from.}
Under Budish's hypotheses~\cite[Definition~5 and Theorem~2]{budish},
a student's budget covers at least \(1/(n+1)\) of the total price
of the seats. At least one bundle in a best division into \(n+1\)
bundles is affordable. The student's favorite affordable schedule
is at least as good, though a course may be oversubscribed.

Procaccia and Wang~\cite[Section~1.4]{pw} asked in 2014 whether
everyone can receive this guarantee with additive valuations and
no extra goods. They reported a positive answer for three agents.
Kurokawa, Procaccia and Wang~\cite[Section~1.4]{kpw} repeated the
question in 2018. For four agents, Schwerdtfeger~\cite[Theorem~1]{schwerdtfeger}
proved that five bundles suffice.

\textbf{Bounds for general \(n\).}
Each \(r\) below suffices without copies. Smaller \(r\) gives a
weakly higher share.
\begin{center}
\small
\renewcommand{\arraystretch}{1.23}
\begin{tabular}{@{}ll@{}}
\toprule
Number of bundles \(r\) & Source\\
\midrule
\(2n-2\) & Aigner-Horev and Segal-Halevi~\cite[Theorem~1.8]{ah}\\
\(\lceil 3n/2\rceil\) & Hosseini and Searns~\cite[Corollary~2]{hs}\\
\(\lfloor 3n/2\rfloor\) & Hosseini, Searns and Segal-Halevi~\cite[Theorem~1]{hss}\\
\(4\lceil n/3\rceil\) & Akrami, Garg, Sharma and Taki~\cite[Theorem~1]{ordinal}\\
\(n+O(\sqrt{n\log n})\) & Ezra and Garbuz~\cite[Corollary~1.1]{ezra}\\
\(n+O(\log^2 n)\) & Feige and Grinberg~\cite[Theorem~2.1]{fg}\\
\bottomrule
\end{tabular}
\end{center}
For \(\lceil3n/2\rceil\) bundles Hosseini, Searns and
Segal-Halevi~\cite[Theorem~2]{hss} give a polynomial-time algorithm.
Their existence proof saves one bundle for odd \(n\). Rounding also
affects comparisons. Rows three and four give six and eight bundles
at \(n=4\), but eighteen and sixteen at \(n=12\).

Corollary~\ref{cor:ordinal} rules out a constant number of extra
bundles even with two valuations. In concurrent work Hosseini and
Shah~\cite[Theorems~1--2]{hosseinishah} also rule out \(n+1\) for
two valuations. They obtain \(n+\Theta(\log n)\) in general,
using a growing number of valuations for the logarithmic lower bound.

\textbf{What if the divider keeps several bundles?}
For \(1\le\ell\le r\), maximizing the sum of the \(\ell\) smallest
bundle values gives the \emph{\(\ell\)-out-of-\(r\) share} of
Babaioff, Nisan and Talgam-Cohen~\cite{bntc}. For goods worth
\(1,2,3\), the \(2\)-out-of-\(3\) share is three. Separating them
attains three, and the divider always loses a bundle worth at
least as much as the best good.

Hosseini, Searns and Segal-Halevi~\cite[Theorem~1 and Section~6]{hss}
proved that \(r=\lfloor(\ell+1/2)n\rfloor\) suffices and asked
about \(r=\ell n+1\). Our example settles \(\ell=1\) negatively
and leaves \(\ell\ge2\) undecided.

\clearpage
\subsection{Copies beyond additive valuations}\label{sec:augmentation}

If twenty-one students enroll in a course with twenty seats,
a vacancy in another course need not help. Budish's
\emph{market-clearing error}~\cite[Definition~1 and Section~III.C]{budish}
measures the discrepancy course by course. For each course subtract
capacity from enrollment, keeping only the positive part if the
course is free. The error is the Euclidean norm of this vector.

Akrami et al.~\cite[Section~1.1]{akramioriginal} trace the use of copies
to this allowance for excess enrollment. They ask both how many
copies we need altogether and how often we must copy a single good.
In the model of Gafni et al.~\cite{gafni} the supply of each good
is fixed in advance.

\textbf{Counting all uses of the goods.}
Barman, Rammohan and Sethia~\cite[Section~1]{brs} also adjust the
supply while keeping the original shares. They count all occurrences
of goods in the allocation. The two counts are related by
\[
  \underbrace{\sum_{a\in N}|A_a|}_{\text{occurrences}}
     =\underbrace{\vphantom{\sum_{a\in N}}\Bigl|\bigcup_{a\in N} A_a\Bigr|}_{\text{different goods used}}
      +\underbrace{\vphantom{\sum_{a\in N}}\cost(A)}_{\text{extra copies}}.
\]
When the total number of occurrences equals \(m\), the number of
extra copies equals the number of unused goods.

\textbf{A bound for all monotone valuations.}
We can define MMS just as before if an agent assigns values directly
to bundles. A valuation is \emph{monotone} if adding a good never
decreases value. For monotone valuations, Barman, Rammohan and
Sethia~\cite[Theorem~3.1]{brs} meet all shares with at most \(m\)
occurrences and \(O(\log m)\) recipients of any one good.

To count extra copies, let each agent choose a bundle uniformly
from their own MMS partition, independently of the other agents
\cite[Proposition~3.3]{akrami}. Each good has one recipient in
expectation and goes unused with probability \((1-1/n)^n\).
Taking expectations in the identity above gives
\[
 \mathbb E[\cost(A)]=m-m\bigl(1-(1-1/n)^n\bigr)=m(1-1/n)^n .
\]
Some choice costs at most this much. Akrami et al.~\cite[Theorem~3.4]{akrami}
also give simultaneous bounds of \(m/e\) on the total and
\(O(\log m/\log\log m)\) on the number of extra copies of any one good.

\textbf{When the bound is tight.}
A valuation is \emph{XOS} if it is the pointwise maximum of finitely
many additive valuations. Akrami et al.~\cite[Theorem~3.1]{akrami}
use as goods the \(n^n\) strings of length \(n\) over
\(\{1,\ldots,n\}\). Agent \(i\) sorts them by their \(i\)th letter.
For a bundle, count how many of its strings lie in each of the
\(n\) classes. The largest count is the agent's value. Each count
is additive, so this valuation is XOS.

Each class contains \(n^{n-1}\) strings. The classes give an MMS
partition, and attaining the share requires an entire class.
Keep one such class per agent. This can only decrease the cost.
The string of chosen letters goes to everyone. A string goes unused
precisely when it avoids the chosen letter at every position. With
\(n^n\) occurrences the cost is therefore \((n-1)^n\), attaining
the expected-cost bound. The shared string needs \(n-1\) copies,
of order \(\log m/\log\log m\) for \(m=n^n\). Barman, Rammohan and
Sethia~\cite[Theorem~3.10]{brs} also obtain a lower bound of this
order on the number of recipients of a single good.

A valuation is \emph{submodular} if the gain from adding a good
cannot increase as a bundle grows. Akrami et al.~\cite[Proposition~3.14]{akrami}
show that \(n-1\) copies can be necessary even then.
Appendix~\ref{sec:grid} compares three valuations on the same goods.

\clearpage
\subsection{Which agents must we be able to serve?}\label{sec:subset}

Suppose \(r\) agents have computed their shares using \(r\) bundles.
We wish to serve any prescribed \(n\) of them. For additive valuations
this is equivalent, as a universal guarantee, to the \(1\)-out-of-\(r\)
guarantee for \(n\) agents. See Hosseini and Searns~\cite[Proposition~1]{hs}
and Akrami et al.~\cite[Lemma~1]{ordinal}. We can discard the other
\(r-n\) agents and keep all the goods. Conversely, given \(n\) agents,
add \(r-n\) arbitrary agents and prescribe the original \(n\).

Feige and Grinberg~\cite[Theorem~1.1]{fg} allow us to choose the \(n\)
recipients but aim for a fraction of their higher \(n\)-bundle shares.
Appendix~\ref{sec:selection} illustrates the two choices on eleven
goods and relates them to lotteries.

\subsection{How the lower bound works}\label{sec:plan}

Put \(n^2\) goods in a square. Every row meets every column, so we
cannot give a row to one agent and a column to another. But if each
good is worth one to everyone, we can simply give everyone a row.
To rule out an allocation we must account for \emph{every} bundle
the agents will accept, including those in neither partition.

Our running example has 174 goods and two groups of 29 agents.
Each group can divide the goods into 58 triples. We choose the values
so that any disjoint allocation meeting all shares would have to
send at least 30 triples to the same group. Which group depends on
the allocation. One copy suffices in this example.

To make the obstruction survive many copies, we use two trees from
OpenAI's work on bin packing~\cite[Lemma~2.1]{openai}. Bin packing
asks how few containers of a given capacity can hold a collection
of items. Here each tree describes a use for the same scarce goods.
One tree must take almost all of them. On the other side, the
values of the remaining goods force three classes of triples to
compete for recipients in one group.

\begin{center}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}lp{.705\linewidth}@{}}
\toprule
Where to read & Question\\
\midrule
Sections~\ref{sec:packing}--\ref{sec:trees} & Why can two trees each meet a limit but fail together?\\
Sections~\ref{sec:toy}--\ref{sec:index} & How does one choice of a good affect many recipients?\\
Sections~\ref{sec:lists}--\ref{sec:parts} & How can each group make a partition of the entire set?\\
Sections~\ref{sec:loss}--\ref{sec:size} & How many copies does a joint allocation require?\\
Sections~\ref{app:order}--\ref{app:round} & When can we satisfy everyone with \(O(\log n)\) copies?\\
\bottomrule
\end{tabular}
\end{center}

\topic{From ranks to goods.}
If each agent lists the goods in decreasing order of value, can
we allocate ranks and then replace them by actual goods?
Bouveret and Lema\^{i}tre~\cite[Proposition~14]{bl} proved this
without copies. Akrami et al.~\cite[Sections~1.1 and~4.1]{akrami}
asked whether it still works with copies. Proposition~\ref{prop:order}
answers yes. It lets us impose a common ranking, allowing ties,
in our lower bounds. We also use it to obtain the \(O(\log n)\)
upper bound for partitions into triples. Sections~\ref{app:order}--\ref{app:round}
are independent of the construction.
\clearpage

\running{Bin packing and allocation}
\section{Bin packing and maximin shares}\label{sec:packing}

The copy problem and bin packing both admit a calculation in which
we can use part of a bundle. We begin with bin packing because it
shows just how much can be lost when we insist on whole bundles.

\subsection{The two programs for bin packing}
Let \(I\) be a finite set of distinct items of rational sizes
\(s_i\in(0,1]\). A bin holds items of total size at most one.
We want to partition \(I\) into as few bins as possible. The possible
contents of one nonempty bin form the set of \emph{configurations}
\[
 \mathcal C=\left\{C\subseteq I:\ C\ne\varnothing,\ 
                                \sum_{i\in C}s_i\le1\right\}.
\]
For every \(C\in\mathcal C\), let \(x_C=1\) if we use that configuration
and \(x_C=0\) otherwise. The minimum number of bins is
\begin{equation}\label{eq:pack}
 \begin{aligned}
 \mathrm{OPT}(I)=\min\quad &\sum_{C\in\mathcal C}x_C\\
 \text{subject to}\quad &\sum_{C\in\mathcal C:\,i\in C}x_C\ge1
                                             &&(i\in I),\\
 & x_C\in\{0,1\} &&(C\in\mathcal C).
 \end{aligned}
\end{equation}
The covering constraints allow us to count an item several times.
To recover a packing, keep one occurrence of each item and delete
the others. No bin becomes too full, and we may discard empty
bins. Conversely, every packing satisfies~\eqref{eq:pack}.

In the \emph{fractional} program we may use a configuration with
any nonnegative weight \(x_C\). Paying \(x_C\) once contributes that
much to the coverage of each item in \(C\). The resulting linear
program has value
\[
 \mathrm{LP}(I)=\min\left\{\sum_{C\in\mathcal C} x_C:
          \ x\in\mathbb R_{\ge0}^{\mathcal C},\
          \sum_{C\in\mathcal C:\,i\in C} x_C\ge1\quad(i\in I)\right\}.
\]
For example, three items \(a,b,c\) of size \(1/2\) require two bins.
Fractionally we can give each pair weight \(1/2\) and each singleton
weight zero.

\begin{center}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}cc@{\qquad}ccc@{}}
\toprule
 & &\multicolumn{3}{c}{Contribution to coverage}\\
\cmidrule(l){3-5}
Configuration & Weight & \(a\) & \(b\) & \(c\)\\
\midrule
\(\{a,b\}\)&\(1/2\)&\(1/2\)&\(1/2\)&0\\
\(\{a,c\}\)&\(1/2\)&\(1/2\)&0&\(1/2\)\\
\(\{b,c\}\)&\(1/2\)&0&\(1/2\)&\(1/2\)\\
\midrule
Total&\(3/2\)&1&1&1\\
\bottomrule
\end{tabular}
\end{center}
This is optimal. Adding the three constraints gives required
coverage three, while each unit of weight covers at most two items.

\textbf{Can a weight exceed one?}
We dropped the upper bounds \(x_C\le1\), but we can truncate
any larger weight to one. Every item in \(C\) still receives one
unit from \(C\) alone, and no other item loses coverage.

\clearpage
\subsection{Can one extra bin account for rounding?}

Another fractional program records only the sizes of the items.
For each distinct size \(s\), write \(m_s\) for its multiplicity.
A \emph{pattern} specifies nonnegative integers \(a_s\) with
\(\sum_s s a_s\le1\). Unlike a configuration, it may ask for more
than \(m_s\) items of size \(s\). Giving the pattern weight \(z\ge0\)
contributes \(a_sz\) toward demand \(m_s\). Let
\(\mathrm{LP}_{\rm type}(I)\) be the minimum total weight covering
all demands. The Modified Integer Round-Up Conjecture asked whether
\[
       \mathrm{OPT}(I)\le\lceil\mathrm{LP}_{\rm type}(I)\rceil+1 .
\]
OpenAI~\cite[Definition~1.1 and Theorem~1.2]{openai} proved that for
each integer \(c\ge0\) there are an instance and an integer \(B\) with
\[
       \mathrm{LP}_{\rm type}(I)=\mathrm{LP}(I)=B,\qquad
       \mathrm{OPT}(I)>B+c .
\]
Thus the gap between the integral and fractional optima can be
arbitrarily large even when there is no fractional part to round.

\subsection{What is the analogous fractional allocation?}

For each agent \(a\), collect the acceptable bundles in
\(\mathcal A_a=\{S\subseteq M:u_a(S)\ge\mu_a\}\). Let \(x_{a,S}\)
indicate whether \(a\) receives \(S\), and let \(y_g\) count extra
copies of \(g\). We seek one bundle per agent at minimum total cost,
\begin{equation}\label{eq:give}
\begin{aligned}
  \min\quad&\sum_{g\in M}y_g\\
  \text{subject to}\quad
     &\sum_{S\in\mathcal A_a}x_{a,S}=1 &&(a\in N),\\
     &\sum_{a\in N}\ \sum_{S\in\mathcal A_a:\, g\in S}x_{a,S}\le 1+y_g
                       &&(g\in M),\\
     &x_{a,S}\in\{0,1\} &&(a\in N,\ S\in\mathcal A_a),\\
     &y_g\in\mathbb Z_{\ge0} &&(g\in M).
\end{aligned}
\end{equation}
Here the fractional optimum is always zero. Allow all variables
to be nonnegative reals and give each bundle of \(a\)'s MMS
partition weight \(1/n\) for \(a\), combining the weights of any
repeated empty bundles. Each agent receives total weight one.
Each partition uses each good once, so the combined demand for the
good is \(n(1/n)=1\). We can take every \(y_g=0\).

\begin{center}\small
\renewcommand{\arraystretch}{1.27}
\begin{tabular}{@{}lll@{}}
\toprule
&Bin packing&MMS allocation\\
\midrule
One choice&Contents of a bin&One agent's bundle\\
Fractional solution&Weights covering every item&Weights from individual partitions\\
Integral solution&Pack each item once&Give each agent one bundle\\
Extra resource&Bins above the rounded bound&Copies beyond the original supply\\
Does one suffice?&No~\cite{openai}&No (Theorem~\ref{thm:main})\\
\bottomrule
\end{tabular}
\end{center}

There is a difficulty in transferring a bin packing example to
MMS. A fractional solution certifies only an average use of each
good. To certify the share, each agent must exhibit \(n\)
\emph{disjoint} acceptable bundles. If all agents agreed on the
valuation, any one of those partitions would already solve the
integral problem.

\clearpage

\running{The competing trees}
\section{Two trees sharing the same quotas}\label{sec:trees}

\subsection{Where should we put a single mark?}

In a rooted tree the \emph{depth} of a vertex is the number of
edges on its path from the root. Each vertex other than the root
has a parent one level closer to the root. Its neighbors one level
farther away are its children. A vertex with no children is a leaf.
We may mark at most \(p_k\) vertices at depth \(k\ge1\), and none at
the root. We call \(p_k\) the \emph{quota} at that depth.

Can we put a mark on every path from the root to a leaf? If the
root \(o\) has one child \(a\) with leaves \(v,w\), a mark at \(v\)
covers only one path. A mark at \(a\) covers both.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\foreach \x/\markA/\markB/\legend in {0/0/0/No marks,4.7/0/1/One path covered,9.4/1/0/Both paths covered}{
\begin{scope}[shift={(\x,0)}]
\draw[edge] (0,2)--(0,1)--(-1.06,0) (0,1)--(1.06,0);
\ifnum\markA=1 \draw[active] (0,2)--(0,1)--(-1.06,0) (0,1)--(1.06,0);\fi
\ifnum\markB=1 \draw[active] (0,2)--(0,1)--(-1.06,0);\fi
\node[vertex,label=right:\(o\)] at (0,2) {};
\node[vertex,label=right:\(a\)] at (0,1) {};
\node[vertex,label=left:\(v\)] at (-1.06,0) {};
\node[vertex,label=right:\(w\)] at (1.06,0) {};
\ifnum\markA=1 \node[marknode] at (0,1) {};\fi
\ifnum\markB=1 \node[marknode] at (-1.06,0) {};\fi
\node[font=\sffamily\small,text=ink] at (0,-.57) {\legend};
\end{scope}}
\end{tikzpicture}
\end{center}

Now give two such trees a \emph{shared} quota \(p_1=p_2=1\).
We use a subscript \(s=1,2\) to identify the tree. Either tree alone
could cover both paths by marking \(a_s\).

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\foreach \x/\s in {0/1,4.6/2}{
\begin{scope}[shift={(\x,0)}]
\draw[edge] (0,2)--(0,1)--(-1.12,0) (0,1)--(1.12,0);
\ifnum\s=1 \draw[active] (0,2)--(0,1)--(-1.12,0) (0,1)--(1.12,0);\else
\draw[accent,line width=1.3pt,dashed] (0,2)--(0,1)--(1.12,0);\fi
\node[vertex,label=right:\(o_{\s}\)] at (0,2) {};
\node[vertex,label=right:\(a_{\s}\)] at (0,1) {};
\node[vertex,label=left:\(v_{\s}\)] at (-1.12,0) {};
\node[vertex,label=right:\(w_{\s}\)] at (1.12,0) {};
\ifnum\s=1 \node[marknode] at (0,1) {};\else \node[marknode] at (-1.12,0) {};\fi
\end{scope}}
\draw[quiet!40] (6.6,-.2)--(6.6,2.25);
\node[anchor=west] at (7,1) {\begin{tabular}{@{}ccc@{}}
Depth & Quota & Mark\\\midrule
1 & 1 & \(a_1\)\\[3pt]
2 & 1 & \(v_2\)
\end{tabular}};
\end{tikzpicture}
\figline{fig:twotrees}{The trees share one mark per depth. Marking \(a_1\) and \(v_2\) (double circles) leaves the dashed path to \(w_2\) uncovered.}
\end{center}

Whatever we mark at depth one, at least one parent remains
unmarked. We would have to mark both of its leaves, but only
one mark is available at depth two.

\subsection{Can we ask for many marks on each path?}

Raise the second quota to two. Either tree by itself can now put
two marks on every path. Together, however, they can mark the
first parent and both leaves of the second tree, reaching every
path. To increase the number of marks guaranteed separately while
still missing a path jointly, we must also change the trees.

\clearpage
\begin{lemma}[Competing trees, {\cite[Lemma~2.1]{openai}}]\label{lem:trees}
For every integer \(d\ge1\) there are two finite rooted trees \(T_1,T_2\)
whose leaves all have the same depth \(h_*\ge1\), and positive integer
quotas \(p_1,\ldots,p_{h_*}\), with the following properties.
\begin{enumerate}\setlength{\itemsep}{2pt}
\item On either tree alone we can mark at most \(p_k\) vertices at
each depth \(k\ge1\) and put at least \(d\) marks on every path from
the root to a leaf.
\item If we mark at most \(p_k\) vertices at each depth \(k\ge1\)
across both trees together, some path from a root to a leaf contains
no mark.
\end{enumerate}
\end{lemma}

Consider \(d=100\). Giving half weight to each mark in the two
separate solutions respects the shared quotas and gives every
path weight at least 50. If marks must be whole, some path gets
zero. We give the construction in Appendix~\ref{app:trees}.

\subsection{Why this conflict matters in bin packing}

A \emph{vertex cover} is a set of vertices containing at least one
endpoint of every edge. In the complete graph on four vertices,
giving every vertex weight \(1/2\) gives every edge total endpoint
weight one. Can we cover the graph with two whole vertices?

\begin{center}
\begin{tikzpicture}[font=\small]
\foreach \sx/\mode/\legend in {0/0/Weight two,4.65/1/Two selected,9.3/2/Three selected}{
\begin{scope}[shift={(\sx,0)}]
\foreach \x/\y/\k in {0/1.9/1,2.2/1.9/2,0/0/3,2.2/0/4}{
\coordinate (n\k) at (\x,\y);}
\draw[edge] (n1)--(n2)--(n4)--(n3)--cycle (n1)--(n4) (n2)--(n3);
\ifnum\mode=1\draw[accent,line width=1.7pt] (n3)--(n4);\fi
\foreach \k in {1,...,4}{
\ifnum\mode=0
\node[circle,draw=ink,fill=ink!7,inner sep=1.2pt,minimum size=16pt] at (n\k) {\(\frac12\)};
\else
\ifnum\k<\numexpr\mode+2\relax\node[circle,fill=ink,inner sep=3.9pt] at (n\k) {};
\else\node[circle,draw=ink,fill=white,inner sep=3.75pt] at (n\k) {};\fi\fi}
\node[font=\sffamily\small,text=ink] at (1.1,-.66) {\legend};
\end{scope}}
\end{tikzpicture}
\figline{fig:cover}{Any two omitted vertices are adjacent. At least three vertices must be selected to cover all six edges.}
\end{center}

OpenAI~\cite[Sections~3--7]{openai} encodes the decision to select
a vertex by giving it a pair of competing trees. Some items play
the role of marks. A path without a mark forces its tree to draw
on a second supply of items. Which tree does so determines whether
the vertex is selected. The endpoints of each edge share a further
supply that runs short if both are left out.

Apply this construction to the four vertices above, with a fixed
allowance of \(c\) extra bins. For some integer \(B\) there are \(5B\)
items, each larger than \(1/6\). At most five fit per bin. Taking half
of each choice at every vertex attains the fractional lower bound
\(B\). A packing in at most \(B+c\) bins would yield a cover of size
at most \(2+4/8<3\)~\cite[Theorem~3.1, Propositions~5.1
and~6.1, and Section~7]{openai}, contradicting Figure~\ref{fig:cover}.

Doron-Arad~\cite[Theorem~1.3]{doron} obtained an
\(\Omega(\logs\mathrm{OPT})\) gap for item sizes arbitrarily close
to one third. Song~\cite{song} proved that, unless
\(\mathrm{P}=\mathrm{NP}\), no deterministic polynomial-time algorithm
can guarantee additive error \(o(\logs\mathrm{OPT})\).
Ripatti~\cite[Theorem~1]{ripatti} obtained a larger gap of order
\(\sqrt{\ln m/\ln\ln m}\) for \(m\) items.
\ifprices Appendix~\ref{app:aps} uses Ripatti's result for the reverse
problem, filling as many bins as possible to at least one. There
we replace a partition by a weighted family of bundles.\fi

For MMS we use just one pair of trees. The contradiction will come
from counting recipients. To begin, we need a good that can play
the role of a mark. It must help many paths even though we put
it in just one triple.
\clearpage

\running{Turning marks into goods}
\section{How can one good help two triples?}\label{sec:toy}

\subsection{Two goods at a vertex and a third good to make up the difference}

Call the goods associated with tree \(T_s\) \emph{side} \(s\),
where \(s=1,2\). A side tells us where a good came from. Agents in
either group may receive goods from either side. At each vertex
make two distinct goods, \(x\in X_s^*\) and \(z\in Z_s^*\).
The star identifies the goods made from the trees.

Let \(x\) require an amount \(r(x)\), and let \(b(z)\) be an upper
bound on what \(z\) can supply. We allow \(x\) and \(z\) to come
from different vertices of the same tree. If \(x\) requires 3 and
\(z\) supplies at most 2, we need a third good. Both sides draw
these goods from a common pool \(D\). Each \(g\in D\) reduces the
requirement by \(\tau(g)\), its \emph{reduction}. To use the triple
\((z,x,g)\) we must have
\begin{equation}\label{eq:need}
               r(x)-\tau(g)\le b(z).
\end{equation}
A reduction of one closes the gap in our example. When \(x\)
and \(z\) already fit, a reduction of zero suffices.

We will use these numbers as \emph{scores}, small adjustments to the
values of goods. For triples of the intended form, value at least
one will mean a nonnegative score sum (Section~\ref{sec:labels}).
The scores of \(x,g\) are \(-r(x),\tau(g)\), while the score of
\(z\) may be any amount up to \(b(z)\) within the range specified
below. Thus~\eqref{eq:need} is necessary.

Why specify only a bound for \(z\)? If we reduce 3 by two, we can
give \(z\) score one and make the sum exactly zero. We use this
freedom to make every triple in a divider's partition worth exactly
one. Once chosen for that group, the score stays fixed.

\subsection{Choosing the numbers}

Take either tree in Figure~\ref{fig:twotrees}. Place an interval
\([L,U)\) at each vertex, with each child's interval inside its
parent's. Use the right endpoint \(U\) for \(r(x)\) everywhere.
For \(b(z)\) use \(U\) at a vertex with children and the left
endpoint \(L\) at a leaf. Only a leaf creates a shortage.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\draw[edge] (0,2.1)--(0,1.05)--(-.84,0) (0,1.05)--(.84,0);
\foreach \x/\y/\a in {0/2.1/o,0/1.05/a,-.84/0/v,.84/0/w}
\node[vertex,label=above left:{\(\a\)}] at (\x,\y) {};
\draw[quiet!45] (1.95,-.35)--(1.95,2.48);
\foreach \xl/\xr/\y/\lt/\rt/\name in {2.6/11.6/2.1/0/1000/o,3.05/11.15/1.05/1/10/a,3.95/4.85/0/2/3/v,8.45/9.35/0/7/8/w}{
\draw[ink,line width=1.1pt] (\xl,\y)--(\xr,\y);
\fill[ink] (\xl,\y) circle (2pt);
\draw[ink,fill=white] (\xr,\y) circle (2pt);
\node[below] at (\xl,\y){\(\lt\)};
\node[below] at (\xr,\y){\(\rt\)};
\node[above,text=ink] at ({.5*(\xl+\xr)},\y){\(\name\)};
}
\end{tikzpicture}
\figline{fig:intervals}{The root interval is \([0,1000)\). The lower two levels use a magnified scale. The filled endpoint is included and the open endpoint is excluded.}
\end{center}

\begin{center}
\begin{tabular}{@{}lcccc@{}}
\toprule
Vertex & \(o\) & \(a\) & \(v\) & \(w\)\\
\midrule
Requirement \(r(x)\)&1000&10&3&8\\
Bound \(b(z)\)&1000&10&2&7\\
\bottomrule
\end{tabular}
\end{center}
\clearpage

\subsection{The shortages at 2 and 7}

Can we meet all four bounds by changing partners alone?
At a \emph{threshold} \(u\), each bound at most \(u\) needs a
different requirement at most \(u\). Call these requirements
\emph{candidates}. At 2 we have one bound and no candidate. At 7
we have two bounds but only the candidate 3. The requirements 3
and 8 end the respective shortages, so we are short by one exactly
on \([2,3)\) and \([7,8)\).

For every depth \(k\ge1\) make \(p_k\) goods, each giving a reduction
equal to the common interval length at that depth. These are the
\emph{intermediate goods} \(D^*\). In the example the two sides
share one reduction of 9 and one of 1.

\textbf{Spend the reduction of 9 on the parent.}
Lowering 10 to 1 gives a new candidate at both 2 and 7.
Sort the requirements again and match them in order to the bounds.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\foreach \y/\s in {2.45/Before,1.05/After,0/Bound}
\node[anchor=east,font=\small\sffamily,text=quiet] at (-.68,\y) {\s};
\foreach \x/\a/\b/\c in {0/3/1/2,2.6/8/3/7,5.2/10/8/10,7.8/1000/1000/1000}{
\draw[quiet!60] (\x,.76)--(\x,.29);
\node[text=ink] at (\x,2.45){\(\a\)};
\node[text=ink,font=\bfseries] at (\x,1.05){\b};
\node at (\x,0){\(\c\)};}
\draw[-stealth,quiet] (.13,2.18)--(2.4,1.3);
\draw[-stealth,quiet] (2.75,2.18)--(5.01,1.3);
\draw[-stealth,quiet] (7.8,2.18)--(7.8,1.32);
\draw[-stealth,accent,line width=1.1pt] (4.96,2.2) to[out=190,in=22] (.2,1.25);
\node[fill=white,text=accent,inner sep=2pt] at (1.83,1.65) {\(-9\)};
\end{tikzpicture}
\figline{fig:shift}{Reducing 10 to 1 frees 3 for the bound 7 and 8 for the bound 10. Each entry in the middle row fits under the bound below it.}
\end{center}

Here are the resulting triples, with subscripts denoting vertices.
Each zero in the third column stands for a different good.
\begin{center}
\renewcommand{\arraystretch}{1.17}
\begin{tabular}{@{}cccc@{}}
\toprule
Bound good & Requirement good & Reduction & Comparison\\
\midrule
\(z_v\)&\(x_a\)&9&\(10-9=1\le 2\)\\
\(z_w\)&\(x_v\)&0&\(3\le 7\)\\
\(z_a\)&\(x_w\)&0&\(8\le 10\)\\
\(z_o\)&\(x_o\)&0&\(1000\le1000\)\\
\bottomrule
\end{tabular}
\end{center}

We used the reduction of 9 once, but it changed the count at
every \(u\in[1,10)\). In general a pair \((x,g)\) adds a candidate
at exactly the thresholds \(u\) for which
\begin{equation}\label{eq:cross}
                    r(x)-\tau(g)\le u<r(x).
\end{equation}
We say the pair \emph{crosses} \(u\). A reduction of one can cross
2 or 7, depending on the requirement we choose. Its interval has
length one, so no choice lets it cross both.

\clearpage
\subsection{Why do the dividers need a best good?}

Whichever side misses the reduction of 9 cannot cover both
shortages with the reduction of 1. This gives us the conflict
between the trees. It also prevents \emph{either} divider from
making a partition, since each has to account for both sides.

Add a good that reduces the root requirement \(F=1000\) to zero.
It supplies a candidate throughout \([0,F)\). We call goods with
reduction \(F\) the \emph{best goods in \(D\)} and write \(D^1\)
for their set. Write \(D^0\) for the goods of reduction zero.
The superscripts give the reduction as a fraction of \(F\).
To complete eight triples we now have one best good, two
intermediate goods and five goods in \(D^0\).

The divider in group 1 uses \(10-9=1\) and \(3-1=2\) on side 1
and \(1000-1000=0\) on side 2. Sorting gives
\begin{center}
\renewcommand{\arraystretch}{1.17}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Bounds on either side&2&7&10&1000\\
\midrule
Side 1 after the intermediate reductions&1&2&8&1000\\
Side 2 after the root reduction&0&3&8&10\\
\bottomrule
\end{tabular}
\end{center}
For group 1 give each \(z\) the score directly under its bound
in the row for its side. For group 2 exchange the two rows.
Each divider now has a partition. Can four agents from each
group share the first partition?

At bound 2 on side 2, the \(z\) score rises from 0 for group 1
to 1 for group 2. The other two scores agree across groups,
so group 2 can take this triple. Give the side 1 triple to group 1.
In each column the two rows exchange places, so on at least one
side the \(z\) score for group 2 is as high as for group 1.
Give group 2 that triple and group 1 the other.

The shortages constrain where the best good goes. We still have
too much freedom to choose who receives the triples.

\subsection{Why make several pairs of goods at each vertex?}

Make two requirements of 3 and two bounds of 2 at the leaf
\([2,3)\). Lowering one requirement to 2 still leaves us one
candidate short. Lowering 10 to 1 at the parent supplies the
second candidate. These two crossings correspond to two marks
on the path. For two marks on every path of either tree alone
and a missed path when the quotas are shared, take \(d=2\) in
Lemma~\ref{lem:trees}.

In general make \(d\) distinct \(x\)'s and \(d\) distinct \(z\)'s at
every vertex. Each leaf creates a shortage of \(d\). A mark lowers
just \emph{one} requirement. We still supply only \(p_k\) intermediate
goods at depth \(k\), and we supply \(d\) best goods in total.

Section~\ref{sec:lists} shows that however we use the intermediate
goods, one side has a shortage of \(d\) at a threshold where none
of them helps. For instance, with 20 candidates for 30 bounds,
nine best goods could bring the count only to 29. All ten are
needed on that side. We next arrange for this choice to determine
who can receive many other triples.
\clearpage

\running{Which agents can use the remaining goods?}
\section{From one missing good to thirty recipients}\label{sec:index}

\subsection{Two possible partners for a new bound}

Return to the small trees and suppose side 2 gets the best good.
We will add enough goods for five triples. Our aim is to make
three of them require recipients from group 1. For now we specify
which classes of goods can occur together. Section~\ref{sec:labels}
will enforce these rules using additive values.

On side 1 enlarge \(Z_1^*\) by a good \(z\) with bound 200 and
\(X_1^*\) by two goods \(x^+,x^-\). Write \(Z_1,X_1\) for the enlarged
classes. A \((Z_1,X_1,D)\) triple consists of one good from each
of the three indicated classes. We want every \(Z_1\) good to belong
to such a triple.

\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}lccc@{}}
\toprule
Recipient & Bound on \(z\)& \(x^+\) requires & \(x^-\) requires\\
\midrule
Group 1 &200&\(\mathbf{200}\)&210\\
Group 2 &200&210&250\\
\bottomrule
\end{tabular}
\end{center}
Suppose for a moment that \(z\) has to take one of the two new
partners. Without the best good, \(z\) and its partner in \(D\)
can supply at most \(200+9=209\). Only the bold entry fits. This
forces both the choice of \(x^+\) and a recipient in group 1.

\subsection{The partner left over}

Where can \(x^-\) go? Add a good \(y\) in a new class \(Y_1\).
It takes a partner from \(X_1\) and one from a new class \(P_1\)
with two goods, an ordinary \(P_1^0\) and a preferred \(P_1^+\).
If \(y\) takes \(x^-\), the score of that partner is the negative
of the last entry in the corresponding row above.

\begin{center}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}lrrrr@{\quad}rr@{}}
\toprule
 & \(y\)& \(x^-\)&\(P_1^0\)&\(P_1^+\)& Sum with \(P_1^0\)& Sum with \(P_1^+\)\\
\midrule
Group 1&200&\(-210\)&0&10&\(-10\)&\(\mathbf{0}\)\\
Group 2&210&\(-250\)&0&30&\(-40\)&\(-10\)\\
\bottomrule
\end{tabular}
\end{center}
The only nonnegative sum uses \(P_1^+\) and a group 1 recipient.
This is why we chose 250. Even though group 2 gives \(P_1^+\)
the higher score, it still falls ten short. Had \(x^+\) been
available, group 2 could have taken it with the ordinary good,
since \(210-210+0=0\).

Repeat on side 2 with the groups interchanged. We have so far
forced two of four new triples into group 1. That is just the
fraction of agents in the group. We need a fifth triple that
follows the first two whichever side misses the best good.

\clearpage
\subsection{A fifth triple that either side can force}

One good in each of \(P_1,P_2\) remains. Add a good of score \(-30\)
for both groups, in a new class \(W\). It must take one partner from
each of \(P_1,P_2\). The entries below are the score sums of its triple.

\begin{center}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}llrrl@{}}
\toprule
From \(P_1\)&From \(P_2\)&Group 1&Group 2&Who accepts?\\
\midrule
Ordinary&Ordinary&\(-30\)&\(-30\)&Neither\\
Ordinary&Preferred&0&\(-20\)&Only group 1\\
Preferred&Ordinary&\(-20\)&0&Only group 2\\
Preferred&Preferred&10&10&Both\\
\bottomrule
\end{tabular}
\end{center}

If \(Y_1\) used the preferred \(P_1\), only the second row can
work. Group 1 must take the \(W\) triple too. If \(Y_2\) used the
preferred \(P_2\), the third row forces group 2. Thus the same
choice that determined the recipients of two triples can determine
a third.

\textbf{Why repeat the five triples?}
The tree goods still account for eight triples. Make \(R\)
collections of new goods, each including two zero reductions.
We now have \(5R+8\) triples. At \(R=10\) the desired count is
\[
                 3R=30>29=(5R+8)/2 .
\]
All ten collections share a single pair of trees and the same
pool \(D\), with just one best good.

\subsection{Why the ten collections must have different values}

We must still let each group divide all the goods. Write \(\Pi_i\)
for group \(i\)'s intended partition. In \(\Pi_2\) we want all ten
\(Y_1\)'s to take plus goods and ordinary \(P_1\)'s. The ten minus
goods then have to go to \(Z_1\)'s. With identical collections,
ten requirements of 250 face ten bounds of 200. At 200 the three
small tree entries on each list cancel. Reducing the root to zero
adds just one of the ten missing candidates.

Instead give collection \(j\) its own bound \(b_j=200+70(j-1)\),
\(1\le j\le10\). We call \(j\) the \emph{index}. Increase the
requirements and \(Y\) scores by the same amount, preserving all
differences within the collection.

\begin{center}\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}lcccc@{}}
\toprule
& Bound on \(Z_{1,j}\)&\(X^+_{1,j}\) requires&\(X^-_{1,j}\) requires&\(Y_{1,j}\) supplies\\
\midrule
Group 1 & \(b_j\)&\(b_j\)&\(b_j+10\)&\(b_j\)\\
Group 2 & \(b_j\)&\(b_j+10\)&\(b_j+50\)&\(b_j+10\)\\
\bottomrule
\end{tabular}
\end{center}

The first minus requirement, 250, now fits under the second
bound, 270. The next, 320, fits under 340, and the last, 880, fits
under the root bound 1000. Reducing the root requirement to zero
frees the tree entry 10 for 200. In place of a shortage of ten
at one threshold, we have a shortage of one at ten separated
thresholds. The same reduction covers all ten.

\clearpage
\subsection{What if the agents exchange partners?}\label{sec:prefixexample}

These exchanges let the divider in group 2 handle side 1. The
table records which classes use the scarce goods in each partition.

\begin{center}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}lccc@{}}
\toprule
Partition & Best good in \(D\)& Preferred \(P_1\)&Preferred \(P_2\)\\
\midrule
\(\Pi_1\) for group 1&\(Z_2\)&\(Y_1\)&\(W\)\\
\(\Pi_2\) for group 2&\(Z_1\)&\(W\)&\(Y_2\)\\
\bottomrule
\end{tabular}
\end{center}

An allocation can make the same exchanges. If side 1 has no best
good, what stops the \(Z_1\) with bound 270 from taking a plus
good from index 1? We can leave that question open. It suffices
to force \emph{some} \(Z_1\) to take the plus good at index 2.

Call the two \(X_1\) goods at index 2 \emph{current}. Five partners
precede them, the three tree entries \(3,8,10\) and the two goods
at index 1. The remaining partners, including the root entry
1000, come later. We count how many triples must draw from each
initial segment of this list.

\begin{center}
\begin{tikzpicture}[font=\small,x=1cm,y=1cm]
\node[font=\footnotesize\sffamily,text=quiet] at (2.4,1.67) {Five earlier partners};
\node[font=\footnotesize\sffamily,text=ink] at (5.97,1.67) {Current};
\foreach \y in {0,.82}{
\foreach \k in {1,...,5}{
\draw[quiet!60,fill=quiet!5] ({.97*(\k-1)},\y) rectangle ++(.87,.54);
\node at ({.97*(\k-1)+.435},\y+.27) {\k};}
\draw[ink,fill=ink!10] (4.98,\y) rectangle ++(.94,.54);
\node[text=ink] at (5.45,\y+.27){\(X_{1,2}^+\)};}
\draw[ink,fill=ink!10] (6.05,0) rectangle ++(.94,.54);
\node[text=ink] at (6.52,.27){\(X_{1,2}^-\)};
\node[anchor=east] at (-.28,1.09){Five \(Z_1\)'s and the first \(Y_1\)};
\node[anchor=east] at (-.28,.27){Include the second \(Y_1\)};
\end{tikzpicture}
\figline{fig:prefix}{The five earlier \(X_1\) goods cannot supply six triples. Adding the second \(Y_1\) raises demand to seven and forces both partners at index 2.}
\end{center}

\textbf{Six triples.}
Consider the five \(Z_1\) goods of bounds \(2,7,10,200,270\)
and the first \(Y_1\). A \(Z_1\) with its reduction supplies at most
\(270+9=279\). The first \(Y_1\) with a \(P_1\) supplies at most
\(210+30=240\). The current minus requires at least 280 and later
partners at least 340. Five earlier goods cannot fill six positions.
The current plus must therefore go to a \(Z_1\), since even its
smaller requirement, 270, exceeds 240. Only group 1 can take
this triple, since group 2 would need 280.

\textbf{Seven triples.}
Add \(Y_{1,2}\). It can supply at most \(280+30=310\) with a
\(P_1\), still below 340. Seven triples now need the five earlier
partners and both current ones. None of the first six can take
the minus. Hence \(Y_{1,2}\) takes it, using a preferred \(P_1\)
and a group 1 recipient.

At every index \(j\) the two counts exceed the \(3+2(j-1)\)
earlier partners by one and two, respectively. The comparisons
persist because a current \(Y_1\) with a preferred \(P_1\) supplies
at most \(b_j+40\), while a later partner requires at least
\(b_j+70\). An earlier \(Y_1\) with a preferred \(P_1\) supplies at
most \(b_j-30\), too little even for the current plus.

The current partners identify distinct triples at distinct indices.
We count ten \(Z_1\) and ten \(Y_1\) triples for group 1. The latter
use every preferred \(P_1\), forcing all ten \(W\) triples into the
same group. We have found 30 recipients where there are only 29.
We next justify the triple forms and quantify the effect of copies.
\clearpage

\running{Thresholds and tree goods}
\section{The numerical construction}\label{sec:lists}

In the example, one missing good affected the count at every
index. To keep a useful count when copies are available, we put
\(d\) distinct goods in place of each indexed good. We use the same
\(d\) in Lemma~\ref{lem:trees}. First we turn that lemma into a
statement about matching two lists of numbers.

\subsection{Matching with ties}

Consider lists of requirements and bounds of equal length, counting
repeated entries separately. Each requirement can be matched to a
different bound at least as large if and only if
\begin{equation}\label{eq:sorted}
  \#\{\text{requirements}\le u\}\ \ge\
  \#\{\text{bounds}\le u\}\qquad\text{for every real }u .
\end{equation}
Necessity follows because each bound on the right needs a distinct
candidate on the left. For sufficiency take \(u\) to be the \(k\)th
smallest bound. Even with ties, at least \(k\) requirements are at
most \(u\), so the \(k\)th smallest requirement fits. Matching in
sorted order therefore works with any ordering of ties
\cite[following equation~(4.2)]{openai}.

\subsection{How large can the remaining shortage be?}

Fix \(d\ge1\) and choose the trees of Lemma~\ref{lem:trees}.
Counting the root in the number \(|T_s|\) of vertices, put
\[
 t_s^*=d|T_s|,\qquad p=\sum_{k=1}^{h_*}p_k .
\]
On side \(s\) we have \(t_s^*\) goods in each of \(X_s^*,Z_s^*\).
The common pool \(D^*\) has \(p\) goods. Before using these goods,
measure the \emph{deficit} at threshold \(u\) by
\[
 \Delta_s(u)=|\{z\in Z_s^*:b(z)\le u\}|
              -|\{x\in X_s^*:r(x)\le u\}|.
\]
A positive deficit violates~\eqref{eq:sorted}. Pairing \(x\) with
\(g\) replaces \(r(x)\) by \(r(x)-\tau(g)\), removing one unit of
deficit at every threshold crossed in~\eqref{eq:cross}. We call
pairs disjoint if no good occurs twice.

\begin{lemma}\label{lem:lists}
Fix an integer \(F>10\). There are rational requirements \(r(x)\)
and bounds \(b(z)\) in \((0,10]\cup\{F\}\), exactly \(d\) entries
of each list equal to \(F\), and rational reductions
\(\tau(g)\in(0,10)\) on \(D^*\), such that
\begin{enumerate}\setlength{\itemsep}{3pt}
\item On either side, \(\Delta_s(u)\in\{0,d\}\), and \(\Delta_s(u)=0\)
outside \((0,10)\).
\item For each side \(s\) separately, there is a set of disjoint pairs
in \(X_s^*\times D^*\) giving at least \(\Delta_s(u)\) crossings
at every \(u\).
\item For every set of disjoint pairs in
\((X_1^*\cup X_2^*)\times D^*\), there are \(s,u\) with
\(\Delta_s(u)=d\) and no crossing at \(u\) by a pair from \(X_s^*\).
\end{enumerate}
\end{lemma}

Part 2 lets each divider draw separately on the entire pool.
Part 3 allows the two sides to share the pool in any way, even
leaving goods unused or pairing goods from different depths.
Some deficit then survives in full.
\clearpage

\begin{proof}[Proof of Lemma~\ref{lem:lists}]
We use the interval and crossing arguments of
OpenAI~\cite[equations~(3.5), (3.13) and Lemmas~3.2, 6.2--6.3]{openai}.

\topic{Placing the intervals.}
Let \(A\) be the largest number of children of any vertex in either
tree. Give each root the interval \([0,F)\). For depth \(k\ge1\)
let
\[
                  \lambda_k=\frac{10}{(2A+2)^k}.
\]
If a parent's interval starts at \(L\), the \(j\)th child at depth
\(k\), numbered from one, receives
\[
        [L+2j\lambda_k,\ L+(2j+1)\lambda_k).
\]
The last right endpoint is at distance at most \((2A+1)\lambda_k\)
from \(L\). This is less than 10 for \(k=1\) and less than
\(\lambda_{k-1}\) thereafter. The intervals are nested along paths,
and all nonroot endpoints lie in \((0,10)\). On a given side, two
depth-\(k\) intervals are separated by at least \(\lambda_k\).
For siblings this follows from the formula. For different parents
it follows by induction from the larger gap at depth \(k-1\).

\topic{Making the goods.}
At a vertex with interval \([L,U)\) make \(d\) requirements equal
to \(U\). Make \(d\) bounds equal to \(L\) at a leaf, or to \(U\)
at a vertex with children. Only the root gives entries equal to
\(F\). For every \(k\ge1\) make \(p_k\) goods of reduction
\(\lambda_k\) in the common pool. Internal vertices cancel in
\(\Delta_s\). Each leaf contributes \(d\) precisely on its interval.
Distinct leaf intervals on a side are disjoint, proving part 1.

\topic{From marks to pairs.}
Take a marking of one tree as in Lemma~\ref{lem:trees}. At each
marked vertex of depth \(k\), pair one requirement \(U\) with a
fresh reduction \(\lambda_k\). The quota ensures enough reductions.
Since \(U-\lambda_k=L\), the pair crosses every point of the
vertex interval. Each leaf interval lies in the intervals of at
least \(d\) marked vertices on its path. This proves part 2.

\topic{From arbitrary pairs back to marks.}
Now start with arbitrary disjoint pairs. A reduction \(\lambda_k\)
paired with \(x\) on side \(s\) crosses \([r(x)-\lambda_k,r(x))\).
Any two leaf left endpoints in this half-open interval are less
than \(\lambda_k\) apart. By the gap bound they lie under the same
depth-\(k\) vertex. Mark that vertex if the pair crosses any such
endpoint. It is the reduction that determines the depth, whatever
the depth of \(x\).

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\draw[active] (0,1.1)--(3.7,1.1) (7.9,1.1)--(11.6,1.1);
\node[above] at (1.85,1.1){\(v\)};
\node[above] at (9.75,1.1){\(w\)};
\draw[quiet,stealth-stealth] (3.75,1.1)--(7.85,1.1) node[midway,fill=white]{gap \(\ge\lambda_k\)};
\foreach \a in {.7,2.3,8.42,10.49}{
\draw[edge] (\a,.58)--++(.54,0);
\fill[ink] (\a,.58) circle (1.85pt);}
\draw[accent,line width=1.1pt] (8.42,.58) circle (4.3pt);
\draw[densely dotted,accent] (5.26,-.05)--(5.26,.69) (8.96,-.05)--(8.96,.69);
\draw[accent,stealth-,line width=1pt] (5.26,0)--(8.96,0) node[midway,below]{reduction \(\lambda_k\)};
\end{tikzpicture}
\figline{fig:gap}{A reduction used on a leaf crosses the circled endpoint. Mark \(w\) at depth \(k\). No leaf under \(v\) can be reached by the same reduction.}
\end{center}

Count repeated marks only once. Each intermediate good places at
most one mark, so the shared quotas hold. Lemma~\ref{lem:trees}
gives a leaf whose entire path is unmarked. At its left endpoint
the deficit is \(d\), and any crossing on that side would have
marked a vertex on the path. This proves part 3.
\end{proof}
\clearpage

\running{Goods and valuations}
\section{The goods and the two valuations}\label{sec:goods}

\subsection{How many goods do we need?}

Once \(d\) and the trees are fixed, so are \(t_1^*,t_2^*,p\).
Choose integers \(R\ge1\) and \(e\ge0\) with \(Rd\ge p\). We use
\(R\) indices and add \(e\) pairs of equal tree entries to adjust
the population. Write \(J\) for the number of goods in a class
with \(d\) goods at each index, and set
\begin{equation}\label{eq:population}
 J=Rd,\qquad t_1=t_1^*+e,\qquad t_2=t_2^*,\qquad
 t=t_1+t_2,\qquad n=5J+t .
\end{equation}
Group \(N_1\) has \(\lfloor n/2\rfloor\) agents and group \(N_2\)
has \(\lceil n/2\rceil\). Write \(v_i\) for the common valuation of
the agents in \(N_i\). We use \(i\) for the recipient's group, \(s\)
for a side of the construction and \(j\) for an index. Write
\(\opp=3-s\) and \(\oth=3-i\).

For \(1\le j\le R\) put
\[
                b_j=200+70(j-1),\qquad F=b_R+170.
\]
Apply Lemma~\ref{lem:lists} with this \(F\). Add \(e\) entries
of requirement \(F\) to \(X_1^*\) and \(e\) of bound \(F\) to
\(Z_1^*\). They cancel in \(\Delta_1\), so the separate pairings
still work. For the joint assertion, temporarily remove all pairs
using the new goods. The missed threshold lies below 10. Restoring
the pairs cannot affect it, since every new requirement remains
above \(F-10>10\) after an intermediate reduction.

Divide \(M\) into \emph{high} goods \(H\) and \emph{low} goods \(L\).
Both groups will value every high good above every low good. The
five classes in each set are
\[
 \begin{aligned}
 H&=Z_1\sqcup Z_2\sqcup Y_1\sqcup Y_2\sqcup W,\\
 L&=X_1\sqcup X_2\sqcup P_1\sqcup P_2\sqcup D,\qquad M=H\sqcup L .
 \end{aligned}
\]
We name the intended triples by their high goods. Each of the first
two rows applies on both sides.
\begin{center}\rowstyle
\begin{tabular}{@{}lcl@{\qquad}lc@{}}
\toprule
High class&Size&Low partners&Low class&Size\\
\cmidrule(r){1-3}\cmidrule(l){4-5}
\(Z_s\)&\(J+t_s\)&\(X_s,D\)&\(X_s\)&\(2J+t_s\)\\
\(Y_s\)&\(J\)&\(X_s,P_s\)&\(P_s\)&\(2J\)\\
\(W\)&\(J\)&\(P_1,P_2\)&\(D\)&\(2J+t\)\\
\bottomrule
\end{tabular}
\end{center}
Thus \(|H|=n\), \(|L|=2n\) and \(|M|=3n\). To see that the partner
counts agree, \(Z_s\) and \(Y_s\) together need \(2J+t_s\) goods
in \(X_s\). The \(Y_s\) triples leave half of \(P_s\) for \(W\),
and the \(Z_1,Z_2\) triples use all \(2J+t\) positions in \(D\).

For every \(s,j\) make \(d\) distinct goods in each of
\(Z_{s,j},Y_{s,j},X_{s,j}^+,X_{s,j}^-\). Thus
\[
\begin{aligned}
 Z_s&=Z_s^*\sqcup\bigsqcup_{j=1}^R Z_{s,j},&
 Y_s&=\bigsqcup_{j=1}^R Y_{s,j},\\
 X_s&=X_s^*\sqcup\bigsqcup_{j=1}^R(X_{s,j}^+\sqcup X_{s,j}^-).
\end{aligned}
\]
Split \(P_s\) into \(J\) preferred goods \(P_s^+\) and \(J\) ordinary
goods \(P_s^0\). The pool \(D\) has \(p\) intermediate goods \(D^*\),
\(d\) best goods \(D^1\) and \(2J+t-p-d\) zero reductions \(D^0\).
The last count is nonnegative since \(J\ge p\) and \(t\ge2d\).
\clearpage

\subsection{How can values enforce the five forms?}\label{sec:labels}

We have specified which triples we want the dividers to use.
An agent, however, may receive any subset of \(M\). We first give
the goods integer labels. A count of their sum will force every
triple into one of the five forms in a disjoint allocation meeting
all shares. With copies, the same count will bound the exceptions.

Give every good \(g\) the label \(\ell(g)\) of its class. The two
groups use the same labels.
\begin{center}\rowstyle
\begin{tabular}{@{}lccccc@{\quad}ccccc@{}}
\toprule
&\multicolumn{5}{c}{Low goods}&\multicolumn{5}{c}{High goods}\\
\cmidrule(r){2-6}\cmidrule(l){7-11}
Class & \(D\)& \(P_2\)& \(P_1\)& \(X_1\)& \(X_2\)& \(Y_2\)& \(Z_2\)& \(Y_1\)& \(Z_1\)& \(W\)\\
Label &0&1&2&5&8&10&11&12&14&16\\
\bottomrule
\end{tabular}
\end{center}
We want each intended triple to have label sum 19. For instance,
the partners of \(Z_1\) have labels 5 and 0, so we assign \(Z_1\)
the label \(19-5-0=14\).

Within each class a rational score \(\sigma_i(g)\in[-F,F]\)
will distinguish goods for group \(i\). Given \(\varepsilon>0\),
choose a rational \(0<\eta<\min\{1/66,\varepsilon/11\}\) and put
\begin{equation}\label{eq:value}
       v_i(g)=\frac13+\eta\left(\ell(g)-\frac{19}3+
                                      \frac{\sigma_i(g)}{4F}\right).
\end{equation}
Doron-Arad~\cite[equation~(2.5) and Claims~2.1--2.2]{doron} uses
an integer and a smaller adjustment to determine which triples fit
in a bin. Here the adjustment depends on the recipient.

The expression in parentheses ranges from \(-19/3-1/4\) to
\(16-19/3+1/4\), hence has absolute value less than ten.
Every value is therefore positive, below \(1/2\) and within
\(\varepsilon\) of \(1/3\). Two scaled scores differ by at most
\(1/2\), so a larger label always wins. Even a good in \(D^0\),
with label and score zero, is worth \(1/3-19\eta/3>0\).

Call a bundle \emph{acceptable} to group \(i\) if its value is at
least one. Write \(\ell(B)\) and \(\sigma_i(B)\) for the sums over
a bundle \(B\). For a triple,
\[
  v_i(B)=1+\eta\left(\ell(B)-19+\frac{\sigma_i(B)}{4F}\right).
\]
The last term inside the parentheses has absolute value at most
\(3/4\), so every acceptable triple has label sum at least 19.
At equality we have the promised test
\begin{equation}\label{eq:test}
 \ell(B)=19\quad\Longrightarrow\quad
 \bigl(v_i(B)\ge1\ \Longleftrightarrow\ \sigma_i(B)\ge0\bigr).
\end{equation}

Which triples have sum 19? Two high goods already contribute 20.
Three low goods with at most one 8 contribute at most \(8+5+5=18\),
and two 8s would require the missing label 3. For the high labels
\(10,11,12,14,16\), respectively, the only completing pairs are
\((1,8),(0,8),(2,5),(0,5),(1,2)\). We obtain exactly
\[
        (Z_s,X_s,D),\qquad(Y_s,X_s,P_s)\quad(s=1,2),
        \qquad(W,P_1,P_2).
\]
The class counts allow a partition into these forms, so
\(\ell(M)=19n\). In a disjoint allocation giving everyone at
least one, each agent needs at least three goods. There are only
\(3n\), so every bundle is a triple. Each label sum is at least
19 and their average is 19. All must equal 19.

\clearpage
\subsection{Which recipients can accept each triple?}\label{sec:scores}

For goods on side \(s\), read the first score column for group
\(s\) and the second for group \(\opp\). On side 2, for instance,
a plus good has score \(-b_j\) for group 2.
\begin{center}
\renewcommand{\arraystretch}{1.32}
\begin{tabular}{@{}lcc@{\qquad}lcc@{}}
\toprule
Good & \(\sigma_s\) & \(\sigma_{\opp}\)&Good&\(\sigma_s\)&\(\sigma_{\opp}\)\\
\midrule
\(X_{s,j}^+\)&\(-b_j\)&\(-b_j-10\)&\(P_s^+\)&10&30\\
\(X_{s,j}^-\)&\(-b_j-10\)&\(-b_j-50\)&\(P_s^0\)&0&0\\
\(Y_{s,j}\)&\(b_j\)&\(b_j+10\)&\(W\)&\(-30\)&\(-30\)\\
\bottomrule
\end{tabular}
\end{center}
Keep the requirements and bounds on the tree goods and give
each \(z\in Z_{s,j}\) bound \(b(z)=b_j\). Both groups give \(g\in D\)
the same score \(\tau(g)\). The remaining data are
\begin{center}
\renewcommand{\arraystretch}{1.23}
\begin{tabular}{@{}lcc@{}}
\toprule
Class & Number & Score for group \(i\)\\
\midrule
\(X_s^*\)&\(t_s\)&\(-r(x)\)\\
\(Z_s^*\)&\(t_s\)&\(\sigma_i(z)\le b(z)\)\\
\(Z_{s,j}\)&\(d\) per index&\(\sigma_i(z)\le b_j\)\\
\midrule
\(D^0\)&\(2J+t-p-d\)&0\\
\(D^*\)&\(p\)&\(\tau(g)\in(0,10)\)\\
\(D^1\)&\(d\)&\(F\)\\
\bottomrule
\end{tabular}
\end{center}
Every specified score belongs to \([-F,F]\), since \(b_R+50<F\).
Only the exact scores of the \(Z_s\) goods remain to be chosen.

Write \(r_i(x)=-\sigma_i(x)\) for \(x\in X_s\). On \(X_s^*\) this
is \(r(x)\) for either group. For \(z\in Z_s\), \(x\in X_s\), \(g\in D\),
the test~\eqref{eq:test} gives
\begin{equation}\label{eq:bound}
 v_i(\{z,x,g\})\ge1\quad\Longleftrightarrow\quad
 r_i(x)-\tau(g)\le\sigma_i(z),\qquad\text{where }\sigma_i(z)\le b(z).
\end{equation}
Thus even before fixing the scores of the \(Z_s\) goods, we can
rule out partners and recipients. We will use three consequences.

\begin{enumerate}\setlength{\itemsep}{7pt}
\item \textbf{\(Z_s\) with a current partner.}
Suppose \(b(z)\le b_j\) and \(g\notin D^1\). Together they supply
strictly less than \(b_j+10\). Of the two kinds of \(X_s\) goods
at \(j\), only \(X_{s,j}^+\) can work and only for group \(s\).
All other choices require at least \(b_j+10\).

\item \textbf{\(Y_{s,j}\) with \(X_{s,j}^-\).}
The two scores add to \(-10\) for group \(s\) and \(-40\) for group
\(\opp\). A preferred \(P_s^+\) changes these to 0 and \(-10\).
The triple must use \(P_s^+\) and go to \(N_s\).

\item \textbf{\(W\) going to \(N_{\opp}\).}
A good from \(P_{\opp}\) supplies at most ten to group \(\opp\).
A preferred \(P_s^+\) is indispensable to cover the 30 required.
For example, \((W,P_1^0,P_2^+)\) has sums \(0,-20\), so its two
values are \(1\) and \(1-5\eta/F\).
\end{enumerate}
\clearpage

\running{The two MMS partitions}
\section{How each group can divide all the goods}\label{sec:parts}

We now choose the remaining scores so that each divider can use
every good exactly once. Fix \(i\in\{1,2\}\). Group \(i\)'s divider
evaluates all of \(\Pi_i\) by \(v_i\), including the triples on the
other side. We reserve the intermediate goods for side \(i\) and
the best goods for side \(\oth\).

\subsection{Assigning the partners}

At each index \(j\) make \(d\) triples of each of the first two kinds
in the table. Make \(J\) of the last kind altogether. Always take
distinct goods.
\begin{center}\rowstyle
\begin{tabular}{@{}lccl@{}}
\toprule
High good&Partner&Partner&Score sum for \(i\)\\
\midrule
\(Y_{i,j}\)&\(X_{i,j}^-\)&\(P_i^+\)&\(b_j-(b_j+10)+10=0\)\\
\(Y_{\oth,j}\)&\(X_{\oth,j}^+\)&\(P_{\oth}^0\)&\((b_j+10)-(b_j+10)+0=0\)\\
\(W\)&\(P_i^0\)&\(P_{\oth}^+\)&\(-30+0+30=0\)\\
\bottomrule
\end{tabular}
\end{center}
This uses all of \(P_1,P_2\). For \(Z_i\) it leaves the \(J\)
indexed plus goods and \(t_i\) tree goods of \(X_i\). For \(Z_{\oth}\)
it leaves the \(J\) indexed minus goods and \(t_{\oth}\) tree goods
of \(X_{\oth}\). The \(2J+t\) remaining \(X\) goods each need
one partner in \(D\).

On side \(i\) start with the tree pairs in part 2 of
Lemma~\ref{lem:lists}. Pair unused intermediate goods with distinct
indexed plus goods there, possible since \(J\ge p\). On side
\(\oth\) match the \(d\) best goods to the \(d\) original root
requirements \(F\). Give every remaining \(X\) good a distinct
zero reduction.

\subsection{Why the bounds suffice}

Each indexed plus requirement on side \(i\) equals its bound
\(b_j\) before reductions. These entries cancel in the deficit,
leaving \(\Delta_i\). The tree pairs remove that deficit at every
threshold, and reducing a plus requirement can only help.

On side \(\oth\) each indexed minus requirement \(b_j+50\) exceeds
its bound. Before the root reductions the deficit at \(u\) is
\begin{equation}\label{eq:profile}
   \Delta_{\oth}(u)+d\,\bigl|\{j:b_j\le u<b_j+50\}\bigr| .
\end{equation}
The indexed intervals have length 50 and start 70 apart. All
lie above the tree intervals in \((0,10)\) and end below \(F\).
Consequently the two terms are never positive together, and the
deficit is at most \(d\). Lowering the \(d\) root requirements from
\(F\) to zero supplies \(d\) candidates throughout \([0,F)\),
the only range in which a deficit is possible.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize]
\draw[quiet,-stealth] (0,0)--(13.45,0) node[right]{\(u\)};
\draw[quiet,-stealth] (0,0)--(0,1.22);
\node[left] at (0,.85){\(d\)};
\foreach \a/\b in {.36/.7,.99/1.42,2.54/3.98,4.55/5.99,6.56/8,10.22/11.66}{
\fill[ink!12] (\a,0) rectangle (\b,.85);
\draw[active] (\a,0)--(\a,.85)--(\b,.85)--(\b,0);}
\foreach \x/\lab in {0/0,2.54/200,3.98/250,4.55/270,5.99/320,6.56/340,8/390,12.95/F}
\node[below] at (\x,0){\(\lab\)};
\node at (9.15,.42){\(\cdots\)};
\node[above] at (1,.85){tree};
\node[above] at (11,.85){last index};
\draw[accent,-stealth,line width=1.1pt] (12.95,-.58)--(0,-.58);
\end{tikzpicture}
\figline{fig:profile}{On side \(\oth\), the tree and indexed shortages occur on disjoint intervals. The arrow shows the thresholds crossed by each root reduction.}
\end{center}
\clearpage

\subsection{Fixing the remaining scores}

By~\eqref{eq:sorted} we may now match the sorted reduced
requirements to the sorted bounds. On each side we sort the tree
and indexed entries \emph{together}. For \(z\) matched to \((x,g)\)
set
\begin{equation}\label{eq:exact}
                   \sigma_i(z)=r_i(x)-\tau(g).
\end{equation}
This rational number is at most \(b(z)\) and lies in \([-F,F]\)
since \(0<r_i(x)\le F\) and \(0\le\tau(g)\le F\). It makes the
three scores sum to zero.

Run this construction once for each group. Choosing \(\sigma_2(z)\)
leaves \(\sigma_1(z)\) unchanged. Each good occurs once in each
partition, and every triple of \(\Pi_i\) has label sum 19 and
score sum zero under \(v_i\). Thus all \(n\) triples are worth
one. Their total value \(n\) rules out a larger minimum, proving
\(\mu_a=1\) for every agent.

\subsection{The complete scores for 58 agents}\label{sec:58}

Take \(d=1,R=10,e=0\) and the two four-vertex trees of
Figure~\ref{fig:twotrees}. Use Figure~\ref{fig:intervals} for the
intervals. The same proof of Lemma~\ref{lem:lists} works since the
leaf gap is \(4>1\) and there is only one depth-one interval per
tree. Thus \(t_1=t_2=4,\ p=2,\ F=1000\). Each side has 14 goods in
\(Z_s\), 10 in \(Y_s\), 24 in \(X_s\) and 20 in \(P_s\). The ten \(W\)'s
and 28 goods in \(D\) bring the total to 174.

For \(\Pi_1\) use the reductions \(10-9=1\), \(3-1=2\) on side 1 and
\(1000-1000=0\) on side 2. All 25 other reductions are zero. Each
ellipsis below continues in steps of 70.
\begin{center}\small\rowstyle
\begin{tabular}{@{}lrrrrrrrrrr@{}}
\toprule
Bounds on either side&2&7&10&200&270&340&\(\cdots\)&760&830&1000\\
\midrule
\(Z_1\) scores for group 1&1&2&8&200&270&340&\(\cdots\)&760&830&1000\\
\(Z_2\) scores for group 1&0&3&8&10&250&320&\(\cdots\)&740&810&880\\
\bottomrule
\end{tabular}
\end{center}
Exchange the two score rows for group 2. Read down the side 2
matching in \(\Pi_1\). The tree requirement 10 goes with bound
200, the first indexed minus requirement 250 with 270, and the
last, 880, with the root bound. Fixing the scores before combining
the two lists would have missed these exchanges.

\subsection{When the two partitions can coexist}

Take \(d=R=1,e=0\), a root with one leaf \([2,3)\) on each side,
and quota \(p_1=1\). Then \(F=370\), \(t_1=t_2=2\) and \(n=9\).
Reduce 3 by one on side \(i\) and 370 by 370 on side \(\oth\) in
\(\Pi_i\). In order of increasing bound the scores are
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
&Bounds&\(\sigma_1\)&\(\sigma_2\)\\
\midrule
\(Z_1\)&\((2,200,370)\)&\((2,200,370)\)&\((0,3,250)\)\\
\(Z_2\)&\((2,200,370)\)&\((0,3,250)\)&\((2,200,370)\)\\
\bottomrule
\end{tabular}
\end{center}
Here the agents can share \(\Pi_2\). Give group 1 its three \(Z_1\)
triples, with score sums \(2-370+370=2,\ 200-3=197,\ 370-210=160\)
for that group. Give it the \(Y_1\) triple too, worth one since
\(200-200=0\). The five agents of group 2 receive the remaining
triples of their own partition. Thus this smaller example needs
no copies.
\clearpage

\running{Allowing extra copies}
\section{What survives when we allow copies?}\label{sec:loss}

Fix an integer \(c\ge0\) and an MMS allocation using at most \(c\)
extra copies. Some bundles may have more than three goods. Some
triples may have label sum above 19, and two triples may share a
good. We first bound how many bundles we must remove to eliminate
all three exceptions.

\begin{lemma}\label{lem:discard}
We can retain at least \(n-37c\) of the assigned bundles as pairwise
disjoint triples of label sum 19, with their original recipients.
\end{lemma}
\begin{proof}
Since every good is worth less than \(1/2\), each bundle has at
least three goods. At most \(3n+c\) occurrences are available.
Set aside the bundles with more than three goods. There are at
most \(c\) of them.

The original label sum is \(19n\), and a copy contributes at most
16. Since labels are nonnegative, the remaining triples have total
label sum at most \(19n+16c\). There are at least \(n-c\) triples,
each of sum at least 19, so their total excess over 19 is at most
\[
                 (19n+16c)-19(n-c)=35c .
\]
Each positive excess is an integer, so we set aside at most \(35c\)
more triples to make every remaining sum equal to 19.

Finally, designate one occurrence of each good still in use. Remove
any triple containing an undesignated occurrence. At most \(c\)
occurrences are undesignated, so in all we have set aside at most
\(c+35c+c=37c\) bundles.
\end{proof}

The excess estimate follows the counting argument of
OpenAI~\cite[Lemmas~3.3--3.4]{openai} and
Doron-Arad~\cite[Claim~2.5]{doron}. A single copy can add 16 to
the available label sum, while removing one large bundle lowers
the sum required of the triples by 19. This accounts for the 35.
A good shared by two triples of sum 19 would escape that count,
which is why we check disjointness separately.

\topic{Which high goods are missing?}
From now on we work with the same retained family. Call a good
\emph{missing} if no retained triple contains it. Let \(q_s\) count
the missing goods in \(Z_s\cup Y_s\), and \(w\) those in \(W\).
Each retained triple accounts for a different one of the \(n\)
high goods, so
\begin{equation}\label{eq:loss}
                      q=q_1+q_2,\qquad q+w\le37c .
\end{equation}

\subsection{Can the two sides split the best goods?}

Each divider used all the best goods on one side. An allocation
may split them, omit goods and exchange partners between the tree
and indexed classes. Even so, the number of best goods available
to one side is limited by the losses on the other.

\begin{lemma}\label{lem:split}
There is a side \(s\) on which at most \(q_{\opp}\) retained \(Z_s\)
triples use a good in \(D^1\).
\end{lemma}

\clearpage
\begin{proof}[Proof of Lemma~\ref{lem:split}]
From the retained triples extract all pairs between
\(X_1^*\cup X_2^*\) and \(D^*\). They are disjoint. Part 3 of
Lemma~\ref{lem:lists} gives a side \(k\) and a threshold
\(u\in(0,10)\) with deficit \(d\) and no crossing on side \(k\).

Let \(m_0\) be the number of requirements at most \(u\) in \(X_k^*\).
Since \(\Delta_k(u)=d\), exactly \(m_0+d\) bounds in \(Z_k^*\)
are at most \(u\). At least \(m_0+d-q_k\) of their goods survive.
Each such \(z\) has distinct partners \(x\in X_k\) and \(g\in D\)
satisfying
\[
       r_i(x)-\tau(g)\le \sigma_i(z)\le b(z)\le u
\]
for its recipient's group \(i\), by~\eqref{eq:bound}.

At most \(m_0\) of these triples can do without a best good.
A larger tree requirement would have to cross \(u\), which no
intermediate reduction does. A zero reduction cannot help, and
even the smallest indexed requirement stays above 190 after
an intermediate reduction.

Thus side \(k\) uses at least \((m_0+d-q_k)-m_0=d-q_k\) of the
\(d\) best goods. At most \(q_k\) remain for side \(s=3-k\).
\end{proof}

The argument forcing the largest reductions onto one side is due
to OpenAI~\cite[Lemmas~6.2--6.3]{openai}. Here each missing high
good can release one reduction. If the missed threshold is on
side 2 and \(q_2=2\), all of side 1 together can use at most two
best goods. We can allow two exceptions in every count below
because we use the \emph{same side} at every index.

\subsection{Which exchanges between indices are possible?}

Fix the side \(s\) given by Lemma~\ref{lem:split}. Let \(m_s\)
count the goods of \(X_s^*\) with requirement at most ten. At
index \(j\), call \(X_{s,j}^+\) and \(X_{s,j}^-\) the \emph{current}
partners. The \emph{earlier} partners are the \(m_s\) small tree
goods and all \(X_s\) goods at indices below \(j\). They number
\[
                  E_j=m_s+2(j-1)d .
\]
The rest are \emph{later}, including the starred requirements \(F\).
In Figure~\ref{fig:prefix} we had \(m_s=3,d=1,j=2\) and \(E_j=5\).

The spacing of 70 and the choice \(F=b_R+170\) give the first
bound below. The other two follow because \(Y_{s,k}\) and \(P_s\)
together supply at most \(b_k+10+30\) to either group.
\begin{center}\rowstyle
\begin{tabular}{@{}lc@{}}
\toprule
Goods & Requirement or combined score\\
\midrule
Later \(X_s\)&\(\ge b_j+70\)\\
\(Y_{s,k}\) with \(k\le j\), together with \(P_s\)&\(\le b_j+40\)\\
\(Y_{s,k}\) with \(k< j\), together with \(P_s\)&\(\le b_j-30\)\\
\bottomrule
\end{tabular}
\end{center}
No \(Y\) in the table can take a later partner. An earlier \(Y\)
cannot even take a current one. A \(Z_s\) with bound at most \(b_j\)
can reach a later partner only with a best good, since all other
reductions are less than ten.
\clearpage

\running{Counting recipients}
\section{How many triples need the same group?}\label{sec:count}

We cannot insist that a triple use a partner of its own index.
Instead we count the first \(j\) indices together. Every earlier
partner used in this prefix is unavailable to the other triples
in it. This argument follows the count of displaced rows in
OpenAI~\cite[Lemma~6.4]{openai}.

\subsection{Two counts at one index}

\topic{First count.}
Select all \(Z_s\) goods of bound at most \(b_j\) and all \(Y_{s,k}\)
goods with \(k<j\). The tree lists have equal counts at threshold
ten, so there are \(m_s\) small tree bounds. Our selection contains
\[
                  m_s+jd+(j-1)d=E_j+d
\]
high goods. At most \(q_s\) are missing. Set aside triples using
an earlier \(X_s\) or a best good. Disjointness limits the former
to \(E_j\) and Lemma~\ref{lem:split} limits the latter to \(q_{\opp}\).
We have at least
\[
                  (E_j+d)-q_s-E_j-q_{\opp}=d-q
\]
triples left. A later partner is impossible, so each uses a
current one. This rules out every earlier \(Y\), leaving only
\(Z_s\) triples without a best good. By the first restriction in
Section~\ref{sec:scores} each uses \(X_{s,j}^+\) and goes to \(N_s\).

\topic{Second count.}
Return to the full retained family and include the \(d\) goods
in \(Y_{s,j}\) in the selection. Make the same allowances for missing
goods, earlier partners and best goods. Now also set aside triples
using the \(d\) current plus goods. At least
\[
                  (E_j+2d)-q_s-E_j-q_{\opp}-d=d-q
\]
triples remain. They must use current minus goods. These are
unavailable to the selected \(Z_s\)'s without a best good and to
the earlier \(Y\)'s under any circumstances. Only \(Y_{s,j}\)
remains. By the second restriction each such triple has the form
\((Y_{s,j},X_{s,j}^-,P_s^+)\) and goes to \(N_s\).

\subsection{Why the counts can be added}

The selections of high goods overlap. The triples counted at the
end of each calculation do not. Each has exactly one \(X_s\)
partner. Its index identifies the step at which we counted the
triple, and its sign identifies the count.

Summing over all \(j\) gives at least
\[
                         U=R(d-q)=J-Rq
\]
recipients in \(N_s\) for \(Z_s\) and at least \(U\) more for \(Y_s\).
The factor \(R\) on \(q\) allows a single missing good to affect
every prefix.

We obtain a third count from the \(W\) triples. The counted \(Y_s\)
triples have already used at least \(U\) of the \(J\) preferred
\(P_s^+\)'s. Every \(W\) triple sent to \(N_{\opp}\) needs one of
these goods by Section~\ref{sec:scores}. Of the \(J-w\) retained
\(W\) triples at most \(J-U\) can go there. At least \(U-w\) go to
\(N_s\). These lower bounds are still valid if negative.
\clearpage

\subsection{The inequality for the copy budget}\label{sec:necessary}

A \(W\) triple contains no \(X_s\) partner, so it contributes to
neither of the first two counts. Each recipient holds just one
bundle. With \(n=5J+t\), we obtain
\begin{equation}\label{eq:three}
 \underbrace{U}_{Z_s}+\underbrace{U}_{Y_s}
    +\underbrace{(U-w)}_W\le |N_s|
    \le\left\lceil\frac n2\right\rceil\le\frac{5J+t+1}{2}.
\end{equation}
By~\eqref{eq:loss}, \(3Rq+w\le3R(q+w)\le111Rc\).
Substituting \(U=J-Rq\), we obtain
\[
            3J-111Rc\le3J-3Rq-w\le\frac{5J+t+1}{2}.
\]
Doubling, subtracting \(5J\) and using \(J=Rd\) gives a necessary
condition for any MMS allocation with at most \(c\) extra copies,
\begin{equation}\label{eq:necessary}
                 \boxed{\ R(d-222c)\le t+1\ } .
\end{equation}
In \(222=2\cdot3\cdot37\), the factor two comes from the group
sizes, three from the classes of high goods we count, and 37 from
the bundles set aside per copy.

\subsection{Exactly one copy for 58 agents}\label{sec:one}

Return to Section~\ref{sec:58}. Without copies \(q=w=0\), so
\(U=10\). If side 2 gets the best good, the three terms
of~\eqref{eq:three} give the following count.
\begin{center}\rowstyle
\begin{tabular}{@{}lr@{}}
\toprule
Reason a triple needs group 1 & Minimum count\\
\midrule
\(Z_1\) uses a current plus without a best good&10\\
\(Y_1\) uses a current minus and a preferred \(P_1\)&10\\
\(W\) has only ordinary \(P_1\)'s left&10\\
\midrule
Recipients required in group 1&30\\
\bottomrule
\end{tabular}
\end{center}
There are only 29 agents in group 1. Giving the best good to
side 1 leads to the same contradiction in group 2.

To attain the shares with one copy, give group 1 the 14 \(Z_2\)
and ten \(Y_2\) triples from \(\Pi_1\). Give group 2 the 14 \(Z_1\)
and ten \(Y_1\) triples from \(\Pi_2\). Each side needs the best
good once. Use the original and one copy. In the two partitions
the other 26 chosen positions in \(D\) carried score zero.
Fill them with any 26 distinct remaining goods of \(D\).
No recipient loses value.

All preferred goods in \(P_1,P_2\) are still free. Give each \(W\)
one from each class. The score sum is \(-30+10+30=10\) for both
groups. Five such triples per group bring each count to
\(14+10+5=29\).

\topic{Why not repeat the whole example?}
With two identical sets of 174 goods and two groups of 58 agents,
each group could take one set and use its own partition. No copies
would be needed. Repeating the indices while keeping a single pair
of trees forces all indices to face the shortage on the same side.
\clearpage

\running{Choosing the parameters}
\section{How large an instance do we need?}\label{sec:size}

\subsection{Given the copy budget}

Fix an integer \(c\ge0\). To violate~\eqref{eq:necessary} we want
\(d-222c\) positive. Choose \(d=222c+1\), take the corresponding
trees and set \(e=0\). This fixes \(t=t_1^*+t_2^*\) and \(p\).
Now take \(R\) large enough that \(Rd\ge p\) and \(R>t+1\).
An allocation within budget would imply \(R\le t+1\), a contradiction.

In particular \(d=223\) rules out a single extra copy, answering
Akrami et al.~\cite[Section~1.2]{akrami}. The number 223 counts
the best goods in \(D\). The population \(5Rd+t\) is much larger.
The trees grow rapidly with \(d\), and we need enough indices to
overcome the \(t\) additional triples. We make no claim of minimality.

To see the margin when \(c=1\) and \(d=223\), our three counts
require at least \(3J-111R=558R\) recipients in one group.
Even the larger group has at most
\[
          \frac{1115R+t+1}{2}=557.5R+\frac{t+1}{2}
\]
agents. The surplus \(R/2\) must exceed \((t+1)/2\), precisely the
condition \(R>t+1\).

\subsection{Given the number of agents}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
First fix \(d\ge2\). For the trees of Appendix~\ref{app:trees}
put \(t_*=t_1^*+t_2^*\). We will realize every population from
the following threshold onward,
\begin{equation}\label{eq:threshold}
                 n_0(d)=t_*+5d(t_*+5d+p+1).
\end{equation}
For \(n\ge n_0(d)\), divide \(n-t_*\) by \(5d\). The quotient \(R\)
and remainder \(e\) satisfy
\[
              n-t_*=5dR+e,\qquad 0\le e<5d.
\]
Adding \(e\) pairs of entries on side 1 gives \(t=t_*+e\), hence
exactly the population \(n\) in~\eqref{eq:population}. The threshold
ensures \(R\ge t_*+5d+p+1>t+1\) and \(Rd\ge p\). We can therefore
construct the valuations and partitions for the prescribed
\(\varepsilon\).

For any MMS allocation let \(c\) count its extra copies. By~\eqref{eq:necessary},
\[
                   d-222c\le(t+1)/R<1.
\]
The left side is an integer, so \(c\ge d/222\).

It remains to choose \(d\) for the given \(n\).
Appendix~\ref{app:growth} gives \(\logs n_0(d)\le2d+1\).
Set \(L_*=\logs n\ge6\) and take \(d=\lfloor(L_*-2)/2\rfloor\).
Then \(d\ge2\) and \(L_*-3\le2d\le L_*-2\). In particular
\(\logs n_0(d)\le2d+1<L_*\). Since the iterated logarithm is
nondecreasing, this strict inequality gives \(n>n_0(d)\).
We conclude that
\[
                  c\ge\frac d{222}\ge\frac{\logs n-3}{444}.
                  \qedhere
\]
\end{proof}
\clearpage

\running{Common rankings and an upper bound}
\section{From ranks back to goods, with copies}\label{app:order}

Sort each agent's values in decreasing order, breaking ties
arbitrarily. In this \emph{ordered instance}, good \(j\) promises
each agent their \(j\)th largest value. Sorting relabels the goods
for each agent separately, preserving all their maximin shares.

Without copies, agents can pick in order of the promised ranks
\cite[Proposition~14]{bl}. With copies this can fail. In Example~C.2
of Akrami et al.~\cite{akrami}, each good may go to two agents.
\begin{center}
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}lccc@{}}
\toprule
Agent & Ranking & Promised ranks & A possible allocation\\
\midrule
\(a\)&\(x,y,z\)&\(1,2,3\)&\(x,y,z\)\\
\(b\)&\(z,y,x\)&\(1\)&\(z\)\\
\(c\)&\(z,y,x\)&\(2,3\)&\(y,x\)\\
\bottomrule
\end{tabular}
\end{center}
At rank one, \(a\) takes \(x\) and \(b\) takes \(z\). At rank two,
\(a\) takes \(y\) and \(c\) can take the other \(z\). Now \(a\)
has no third distinct good available. The last column avoids this
problem by giving \(c\) the promised \(y,x\).

Akrami et al.~\cite[Section~1.1 and Proposition~4.1]{akrami} proved
the reduction when the \(t\) best ranks are copied once each and
their \(2t\) occurrences go to distinct agents. They asked about
the general case. We can handle it by undoing the sort.

\begin{proposition}\label{prop:order}
For additive valuations, every allocation in the ordered instance
can be converted in polynomial time to an allocation of the original
goods. Each agent receives the same number of goods, each at least
as good as its corresponding promise. Neither the total number of
extra copies nor the largest number of recipients of a good increases.
\end{proposition}

\begin{proof}
Use one column per good and sort all agents' rows by the same
comparisons. For instance, make \(m\) left-to-right passes, placing
the larger of each adjacent pair on the left. Start with the given
allocation of ranks and undo the comparisons in reverse order.

Consider columns \(x,y\). Agents holding both or neither keep their
columns. Let \(p\) agents hold only the left and \(q\) only the right.
The first \(p\) need the better of their two entries before the
comparison. The other \(q\) can take either. Pair agents across
the lists until one list is empty. Give the first agent in each
pair their better column and the second the other column. Unpaired
agents take their better column. Break ties arbitrarily.

Let \(t\) agents hold both columns. Each pair uses each column
once, so the new counts lie between \(t+\min(p,q)\) and
\(t+\max(p,q)\). The larger count cannot increase, and the number
of used columns cannot decrease. Subtracting the latter from the
fixed number of occurrences shows that the cost cannot increase.

For agents keeping both columns, match entries in order of value.
Composing the matchings gives a distinct good per promise for
each agent. The \(O(m^2)\) comparisons take \(O(nm^2)\) work in all.
\end{proof}

The copied goods may change. If every rank was used, every good
remains in use and the cost is unchanged. Sorting the valuations
in Theorem~\ref{thm:main} and Corollary~\ref{cor:ordinal} preserves
each partition after relabeling. Any cheaper allocation of ranks
would transfer back. Both lower bounds therefore hold with a
common ranking, allowing ties.

\clearpage
\section{An upper bound when every divider can use triples}\label{app:round}

Having \(3n\) goods alone does not ensure such partitions.
For six goods worth \(5,1,1,1,1,1\), the two-bundle share is five,
yet every division into triples leaves a triple worth three.

\begin{proposition}\label{prop:round}
If every agent has an MMS partition into triples, then \(O(\log n)\)
extra copies suffice, with at most one extra copy per good. The agents
may all have different additive valuations.
\end{proposition}

We combine the counts of requests for initial segments of ranks
in Feige and Grinberg~\cite[Lemma~2.2 and Appendix~A]{fg} with
rounding in blocks as in Eisenbrand, P\'alv\"olgyi and
Rothvo\ss~\cite[Theorem~8]{epr}.

\begin{proof}
Work with ranks by Proposition~\ref{prop:order}. Fix an MMS
partition into triples for each agent. A triple requests its three
ranks, and a request for \(j\) accepts any rank at most \(j\).
Put \(D=6\lceil\log_{4/3}(4n)\rceil\). We first choose one triple
per agent with at most \(k+D\) requests for the first \(k\) ranks,
simultaneously for all \(k\).

\textbf{Starting weights.}
Start every triple at weight \(1/n\). The weights sum to one
for each agent and for each rank, which occurs once per partition.
Keep these \(4n\) sums fixed and all weights in \([0,1]\).
The feasible vectors form a bounded polytope, a bounded set cut
out by linear constraints. It is nonempty, so it has an \emph{extreme
point}, a vector we cannot write as the midpoint of two distinct
feasible vectors.
At most \(4n\) of its weights are fractional (strictly between
zero and one). Otherwise their columns would be linearly dependent,
allowing a small move in both directions along a dependence.

\textbf{One round.}
Freeze integral weights. For the \(f>0\) fractional weights, sort
their \(3f\) requests by increasing rank, breaking ties arbitrarily.
Replace the old rank or block equations by one per full block of
twelve consecutive requests, preserving the total weight in that
block with multiplicities. Keep each agent's sum fixed. A short
final block keeps its sum too, since each variable occurs three times.

Take an extreme point with these equations and the same bounds.
There are at most \(f/4\) full blocks and \(f/2\) agents with
fractional weights, since one fractional weight cannot complete
an integral sum. The same dependence argument leaves at most
\(3f/4\) fractional weights.

The first \(k\) ranks cut at most one block. The two pieces change
weight by opposite amounts, and the shorter has at most six entries.
After at most \(\lceil\log_{4/3}(4n)\rceil\) rounds at most one
fractional weight remains, hence none. Each agent has one triple,
and the initial weight \(k\) has increased by at most \(D\).

\textbf{Filling the requests.}
If \(n\le3D\), the \(n-2\) bound of Akrami
et al.~\cite[Theorem~3.6]{akrami} suffices. Otherwise set aside
the agents making the first \(D\) requests in rank order.
Remove all their requests. Of the \(s\le k+D\) requests for the
first \(k\) ranks, at least \(\min(s,D)\) are gone. At most \(k\)
remain. Thus the \(j\)th remaining request asks for a rank at
least \(j\), and we can give it rank \(j\).

For the at most \(D\) agents set aside, choose mutually disjoint
triples from their own partitions. Fewer than \(3D<n\) goods
have been chosen so far in this stage. They meet fewer than \(n\)
triples of the next partition, so choose one they miss. Only ranks
used in both stages need copies, at most \(3D\) in all and one
per rank. Proposition~\ref{prop:order} preserves both bounds.
\end{proof}

\clearpage
\running{Consequences and questions}
\section{The cost of closing a shortfall}\label{sec:close}

\subsection{Does a smaller loss mean an easier repair?}

Give each agent in Theorem~\ref{thm:main} any three goods, using
each good once. Every agent gets more than \(1-3\varepsilon\).
For \(\varepsilon<1/15\), every triple beats every pair. Thus no
agent prefers another's bundle after any one good is removed
from it. This property is called \emph{envy-freeness up to any
good} (EFX). For a common ranking, Akrami and
Reichert~\cite[Theorem~1]{ar} obtain EFX together with the
\(1\)-out-of-\(\lceil3n/2\rceil\) guarantee. Even with such a ranking,
closing a shortfall smaller than \(3\varepsilon\) for everyone
in our examples can require arbitrarily many copies.

For comparison, Feige and Grinberg~\cite[Theorem~1.1 and Sections~2--3]{shortfall}
give two nearly equal groups and \(4n\) goods for every sufficiently
large \(n\). Every disjoint allocation gives some agent at most
\(1-1/(96\log_2 n)\) times their share. Take
\(\varepsilon<1/(288\log_2 n)\). Our triples then guarantee a smaller
loss. We can even match the number of goods by adding \(n\) goods
worth zero to everyone. Removing them from any bundle preserves
its value, hence also the shares and the minimum copy cost.
\ifcomparison

In the balanced examples of Feige and Grinberg, however, a copy
of \emph{any} positive-valued good closes the shortfall. In both
goods examples of Ezra and Garbuz~\cite[Theorems~1--2]{eg}, any
prescribed good works. Appendix~\ref{app:comparison} gives explicit
allocations.
\fi

\subsection{How many copies can triples require?}

For two additive valuations and \(3n\) goods, Theorem~\ref{thm:main}
gives a worst-case lower bound of \(\Omega(\logs n)\). Feige and
Grinberg~\cite[Corollary~6.2]{fg} give an upper bound of
\(O(\log^2 n)\). If each divider can use triples,
Proposition~\ref{prop:round} gives \(O(\log n)\) directly.

Does the logarithmic upper bound require partitions into triples?
The ordinal bound of Hosseini and Shah~\cite[Theorem~2]{hosseinishah}
also gives it for arbitrary additive valuations on \(3n\) goods.
Indeed, take \(k=n-\lceil C\log n\rceil\) for a sufficiently large
constant \(C\). For large \(n\), any \(k\) agents can receive their
\(n\)-bundle shares without copies, since \(k+\lceil C\log k\rceil
\le n\). Section~\ref{sec:bounds} then gives at most
\(3n(n-k)/k=O(\log n)\) copies, at most one per good.

For two valuations, what is the rate of growth between these
bounds when both groups can divide the goods into triples?

\subsection*{Acknowledgments}

I thank Kiana Razavi and Ghazal Sayyadfar for their discussions and
suggestions during the search for the counterexample.

\clearpage

\appendix
\running{The tree construction}
\section{Growing the two trees}\label{app:trees}

We follow OpenAI~\cite[Lemma~2.1]{openai}, using the same number
of continuations at each branching point within a phase. This
modification of their equation~(2.4) lets us count the leaves
directly in Appendix~\ref{app:growth}.

\begin{proof}[Proof of Lemma~\ref{lem:trees}]
Grow a single auxiliary tree in phases. We will color one vertex
per phase on each path, either red or blue. The colors determine
which paths the two trees inherit. All colors are fixed before
any marks are chosen.

\topic{One phase.}
Start with a root. Suppose the current leaves \(u_1,\ldots,u_K\)
are at depth \(h\). A phase adds \(K\) levels, with quota
\(p_{h+i}=2^{i-1}\) on the \(i\)th new level.

From \(u_i\) grow \(2^i\) paths of length \(i\) meeting only at
\(u_i\). Color half the endpoints red and half blue. If \(i<K\),
extend each colored endpoint by \(2^K\) paths of length \(K-i\)
meeting only at that endpoint. Use fresh vertices throughout,
leaving all other new vertices uncolored. The new leaves are
at depth \(h+K\). Carry out \(f=2d-1\) phases in all.

\begin{center}
\begin{tikzpicture}[font=\small,x=1cm,y=1cm]
\foreach \x/\nn in {0/1,6.85/2}{
\node[vertex,label=above:{\(u_{\nn}\)}] at (\x,2.2) {};}
\foreach \x/\col in {-1.47/accent,1.47/ink}{
\draw[edge] (0,2.2)--(\x,1.1);
\foreach \y in {-1.05,-.35,.35,1.05}{
\draw[edge] (\x,1.1)--(\x+\y,0);
\node[vertex] at (\x+\y,0) {};}
\fill[\col] (\x,1.1) circle (3.1pt);}
\foreach \x/\col in {4.6/accent,6.1/accent,7.6/ink,9.1/ink}{
\draw[edge](6.85,2.2)--(\x,0);
\node[vertex] at ({(6.85+\x)/2},1.1) {};
\fill[\col] (\x,0) circle (3.1pt);}
\node[vertex] at (0,2.2) {};
\node[vertex] at (6.85,2.2) {};
\node[below,font=\sffamily\footnotesize,text=quiet] at (0,-.17){Four continuations per endpoint};
\node[below,font=\sffamily\footnotesize,text=quiet] at (6.85,-.17){Four colored endpoints};
\end{tikzpicture}
\figline{fig:grow}{The second phase starts with two leaves and adds levels of quotas one and two. Each path receives one new color. Earlier colors are omitted.}
\end{center}

\topic{An unmarked path through every phase.}
Suppose we have reached \(u_i\) without meeting a mark. The
first \(i\) new levels permit \(1+2+\cdots+2^{i-1}=2^i-1\) marks
in all. The \(2^i\) paths out of \(u_i\) are disjoint after \(u_i\),
so at least one reaches a colored endpoint unmarked. If \(i<K\),
the \(2^K\) continuations outnumber even the whole phase's quota
of \(2^K-1\). One continuation also escapes. Starting at the
unmarked root, we can therefore reach a final leaf.

\topic{Two trees.}
Each full path has \(2d-1\) colored vertices. Exactly one color
appears at least \(d\) times. In one copy of the tree take the union
of the paths with a red majority to form \(T_1\). In a second copy
use the paths with a blue majority to form \(T_2\). Either color
is available at each phase, so both trees are nonempty and their
leaves retain the final depth.

At depth \(h+i\) only the paths out of \(u_i\) contribute colored
vertices, \(2^{i-1}\) of each color before pruning. Thus on \(T_1\)
alone we may mark all red vertices, and on \(T_2\) alone all blue
vertices. Each path gets at least \(d\) marks.

Given a joint marking, project it to the auxiliary tree, merging
duplicates. The quotas still hold. The unmarked path just proved
to exist belongs to one of our two trees and remains unmarked there.
\end{proof}

\clearpage
\running{The size of the instance}
\section{How the number of agents grows}\label{app:growth}

For \(d\ge2\) we need the estimate
\[
                        \logs n_0(d)\le2d+1
\]
for the population threshold in~\eqref{eq:threshold}. We derive it
by counting leaves before pruning. For iterated logarithms in bin
packing, see the gap estimate of Doron-Arad~\cite[Section~3]{doron}
and the hardness bound of Song~\cite{song}.

\subsection*{Leaves and quotas}

Let \(K_j\) count the leaves of the auxiliary tree after \(j\)
phases, with \(K_0=1\). If \(K=K_j\), each \(u_i\) for \(i<K\)
gives \(2^i\) endpoints with \(2^K\) continuations each.
The last leaf \(u_K\) contributes \(2^K\) endpoints directly. Thus
\[
 K_{j+1}=\sum_{i=1}^{K-1}2^i2^K+2^K=4^K-2^K,\qquad
             2^{K_j}\le K_{j+1}\le 4^{K_j}.
\]
Already for \(d=2\) there are three phases.
\begin{center}\rowstyle
\begin{tabular}{@{}lrrr@{}}
\toprule
Phase & Leaves at start & Quota added & Leaves at end\\
\midrule
1 & 1 & 1 & 2\\
2 & 2 & 3 & 12\\
3 & 12 & \(4\,095\) & \(16\,773\,120\)\\
\bottomrule
\end{tabular}
\end{center}

Put \(S=K_f\), where \(f=2d-1\). A phase starting with \(K\)
leaves adds \(K\) levels of total quota \(2^K-1\). Both quantities
are bounded by the increase in the number of leaves. Indeed,
\(K\le2^K-1\) and \(K_{j+1}=2^K(2^K-1)\) give
\(K_j\le2^{K_j}-1\le K_{j+1}-K_j\). Summing yields
\[
 d\le f\le h_*=\sum_{j=0}^{f-1}K_j
       \le p=\sum_{j=0}^{f-1}(2^{K_j}-1)\le S-1 .
\]

\subsection*{Vertices and the threshold}

The majority colors partition the \(S\) final leaves between
the two trees. Fix a depth and choose a descendant leaf of each
vertex at that depth, allowing a leaf to represent itself.
Distinct vertices in one tree have disjoint sets of descendants,
and the two trees have disjoint leaf sets. Thus there are at most
\(S\) vertices per depth in total. Substituting in~\eqref{eq:threshold},
\[
 t_*=d(|T_1|+|T_2|)\le d(h_*+1)S\le S^3,\qquad
 n_0(d)\le S^3+5S(S^3+6S+1)\le128 S^4 .
\]
To measure the effect of one more phase, write \(V_j=128K_j^4\).
The leaf recurrence gives
\[
       \log_2 V_{j+1}\le 7+8K_j\le V_j,\qquad
       \logs V_{j+1}\le1+\logs V_j .
\]
Start at the third phase, which exists since \(d\ge2\).
From \(K_3\le4^{12}=2^{24}\) we get \(V_3\le2^{103}\) and
\(\logs V_3\le5\), since \(103<2^{16}\) and \(\logs16=3\).
The remaining \(f-3\) phases give
\[
             \logs n_0(d)\le\logs V_f\le5+(f-3)=2d+1 .
\]
\clearpage

\running{Other valuations and recipients}
\section{The same partitions, three different copy counts}\label{sec:grid}

How much does the cost depend on the bundles an agent will
accept outside a chosen partition? Adapt the examples of
Akrami et al.~\cite[Theorem~3.1 and Proposition~3.14]{akrami}
to two groups of sizes \(1\le n_1\le n_2\), with \(n_1+n_2=n\).
Arrange \(n^2\) goods in a square. A \emph{line} is a row for the
first group and a column for the second.

In all three cases every singleton is worth one and each agent's
lines form an MMS partition with share \(n\). The arrays show
optimal allocations for \(n_1=n_2=2\). Each entry counts recipients
of that good, so a two represents one extra copy.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\foreach \off/\kind/\count in {0/XOS/4 copies,4.9/Submodular/2 copies,9.8/Additive/0 copies}{
  \begin{scope}[shift={(\off,0)}]
  \node[font=\small\bfseries] at (1.28,2.12) {\kind};
  \foreach \i in {1,...,4}{
    \foreach \j in {1,...,4}{
      \pgfmathtruncatemacro{\uses}{\off==0 ? (\i<=2)+(\j<=2) : (1+(\off<6)*(\i==\j)*(\i<=2))}
      \ifcase\uses \def\bg{black!4}\def\fg{quiet}\or
         \def\bg{white}\def\fg{black}\or
         \def\bg{ink!16}\def\fg{ink}\fi
      \path[fill=\bg] ({.64*(\j-1)},{.46*(4-\i)}) rectangle ++(.64,.46);
      \node[text=\fg] at ({.64*(\j-.5)},{.46*(4.5-\i)}) {\ifnum\uses=2\bfseries\fi\uses};
    }}
  \draw[draw=quiet!52,step=1,xstep=.64,ystep=.46,line width=.28pt] (0,0) grid (2.56,1.84);
  \node[text=ink,font=\small\sffamily] at (1.28,-.29) {\count};
  \end{scope}
}
\end{tikzpicture}
\end{center}

\noindent\textbf{XOS.}
For each line count the goods of the bundle on that line.
The largest of these additive counts is the value. To attain
the maximum \(n\) the agent needs an entire line. Keep one line
per agent, for \(n^2\) occurrences. At least \(n-n_1\) rows and
\(n-n_2\) columns are unchosen. Their intersections leave at least
\((n-n_1)(n-n_2)=n_1n_2\) goods unused, so at least \(n_1n_2\)
copies are required. Choosing distinct rows within the first
group and distinct columns within the second attains the bound.

This is the largest possible cost for two valuations on \(n^2\)
goods. More generally, for \(m\) goods choose \(n_i\) distinct
bundles uniformly from group \(i\)'s MMS partition, independently
between groups. A good costs one copy exactly when both groups
use it, an event of probability \((n_1/n)(n_2/n)\). Some choice
costs at most the sum of the expectations, hence at most
\(\lfloor mn_1n_2/n^2\rfloor\) copies by integrality.

The same square explains the failure of ordinal guarantees for
XOS valuations~\cite[Main Theorem~4]{akrami}. Keep the \(n\)
agents but use an \(r\)-by-\(r\) square for any \(r\ge n\).
Each \(1\)-out-of-\(r\) share is \(r\). A full row and a full
column always meet.

\textbf{Submodular.}
Give a bundle of fewer than \(n\) goods its size as value.
At size \(n\) give it value \(n\) if it is a line and
\(n-\tfrac12\) otherwise. Every larger bundle is worth \(n\).
To check diminishing gains, the first \(n-1\) additions each
gain one. The next gains one or a half, the following one at
most a half, and all later gains are zero.

Give the second group the first \(n_2\) columns. Give each agent
in the first group one of the remaining \(n_1\) columns and a copy
of a distinct good from the first \(n_2\) columns. Each of these
agents now has \(n+1\) goods. This costs \(n_1\) copies.

To see that \(n_1\) copies are necessary, everyone needs at least
\(n\) goods. With fewer than \(n_1\) copies, at least \(n_2+1\)
agents would have exactly \(n\) goods and would need full lines.
They must include agents from both groups. List a row first and
a column second. Every line after the first meets an earlier line,
so these agents alone require at least \(n_2\ge n_1\) copies.

Akrami et al.~\cite[Proposition~3.14]{akrami} obtain \(n-1\) as a lower
bound by applying this rule to the strings in Section~\ref{sec:augmentation}.
A line for agent \(i\) consists of all \(n^{n-1}\) strings with a given
letter in position \(i\). Two lines for different agents share
\(n^{n-2}\ge n-1\) goods. If at most one agent gets a line, at
least \(n-1\) agents need more than \(n^{n-1}\) goods each.

\textbf{Additive.}
If a bundle is worth its size, simply give each agent a different
row. The challenge in the additive construction is to exclude
rearrangements like this using only individual good values.

\clearpage
\section{Which agents can receive a full share?}\label{sec:selection}

Add one agent with valuation \(v_1\) to the eleven-good example
in Section~\ref{sec:example}. From the resulting three agents of
the first type and two of the second, choose four recipients.
We can compute their shares either before or after the choice.

\begin{center}
\renewcommand{\arraystretch}{1.35}
\begin{tabular}{@{}cccc@{}}
\toprule
\multicolumn{2}{c}{Recipients} & \multicolumn{2}{c}{Can all four meet the target without copies?}\\
\cmidrule(r){1-2}\cmidrule(l){3-4}
\(v_1\)&\(v_2\)& Five bundles, target \(16\) & Four bundles, target \(21\)\\
\midrule
\(2\)&\(2\)& Yes & No\\
\(3\)&\(1\)& Yes & Yes\\
\bottomrule
\end{tabular}
\end{center}
The first row is the example of Ezra and Garbuz~\cite[Section~3]{eg}.
For the second, give \(abc,def,ghi\) to the three agents using
\(v_1\) and \(jk\) to the agent using \(v_2\). Their values are
\(21,21,21,24\). At target \(16\) all five choices work.
At \(21\) only the two choices omitting a \(v_2\) agent work.

\textbf{Prescribing the recipients.}
In the \((\alpha,\beta)\)-MMS guarantee of Hosseini and
Searns~\cite[Section~3]{hs}, any prescribed \(\lfloor\alpha r\rfloor\)
of \(r\) agents must receive at least \(\beta\) times their original
shares. They proved this for \((2/3,1)\)~\cite[Theorem~3]{hs}.
By Section~\ref{sec:subset}, the bound of Feige and
Grinberg~\cite[Theorem~2.1]{fg} lets us prescribe all but
\(O(\log^2 r)\) agents. Indeed, if \(n+C\log^2 n\) bundles suffice,
take \(n=r-\lceil C\log^2 r\rceil\) for large \(r\). The same
argument with Hosseini and Shah~\cite[Theorem~2]{hosseinishah}
leaves out only \(O(\log r)\).

\textbf{Choosing the recipients.}
Feige and Grinberg~\cite[Theorem~1.1]{fg} call the \(r-n\) extra
candidates \emph{agent redundancy}. We may choose the \(n\)
recipients, but now compare with their \emph{\(n\)-bundle} shares.
Fix \(\lambda>0\) and \(0<\rho<1\). If \(r\ge(1+\lambda)n\) and
\(n\) is sufficiently large, some \(n\) agents can each receive
at least \(\rho\mu_a^{(n)}\). Their later work~\cite{fglimit} and
Lin et al.~\cite{lin} give this approximation even for \(r=n\).

For exact shares the choice may still be impossible. Feige and
Grinberg~\cite[Section~3.1]{shortfall} take \(3b-3\) candidates
of each type, where \(b\ge4\) is a power of two. Serving \(n=4b-2\)
of them would require at least \(3b-2\) recipients of one type,
one more than the entire pool supplies. For \(b=4\), no choice
of 14 out of 18 works.

The proof of Corollary~\ref{cor:ordinal} allows fewer extra
candidates but also lowers the targets. For \(r=n+h\),
\(\logs r\ge6\) and \(1332h<\logs r-3\), no choice of \(n\)
recipients works even for the \(r\)-bundle shares.

\topic{Can a lottery spread the shortfall?}

If we can serve every set of \(k\) agents, choose such a set
uniformly at random and give its members their full \(n\)-bundle
shares~\cite[Remark~1]{hs}. Each agent fails with probability
at most \(1-k/n\). The two bounds for prescribed recipients above
give \(O(\log^2 n/n)\) and \(O(\log n/n)\), respectively.

Ezra and Garbuz~\cite[Corollaries~1.2--1.3]{ezra} also require
expected value at least \(u_a(M)/n\) for every agent. One lottery
achieves this with individual failure probability
\(O((\log n/n)^{1/3})\). Another preserves the expectation and
gives everyone their \(1\)-out-of-\(r\) share in every outcome,
for \(r=n+O(n^{2/3}(\log n)^{1/3})\).

In Theorem~\ref{thm:main}, every disjoint allocation leaves at
least \((\logs n-3)/1332\) agents short by~\eqref{eq:people}.
Under any lottery over such allocations, the individual failure
probabilities sum to the expected number who fall short. At least
one agent therefore fails with probability at least
\((\logs n-3)/(1332n)\).

\ifcomparison
\clearpage
\fancyfoot[L]{\lhtext{Comparison of examples}}
\section{How much does one copy repair?}\label{app:comparison}
\subsection*{The examples of Ezra and Garbuz}

In the eleven-good example of Section~\ref{sec:example}, we copied
\(a\). What if someone else chooses the good? Group 2 values each
of \(abc,def,ghi\) at \(20\) and \(jk\) at \(24\). Give group 2
\(jk\) and one of the first three bundles that avoids the prescribed
good. Its copy brings the latter bundle to at least \(21\).
Group 1 takes the two remaining bundles.

\begin{proposition}\label{prop:eg}
In the additive goods examples of Ezra and
Garbuz~\cite[Theorems~1 and~2]{eg}, one extra copy of \emph{any}
prescribed good suffices to meet every maximin share.
\end{proposition}
\begin{proof}
For the large instances we use the partition in their Lemma~6.
The point is to evaluate the divider's bundles from the other
agents' perspective.

Take \(n\ge2^{16}\) and \(k=8\lceil\log_2 n\rceil\ge128\).
Each agent has a set \(S\) of \(k\) labels in \(\{0,\ldots,2k-1\}\).
Write \(H=17k^2\), \(T=4kH\), \(x_j=k(6k+j)\) and
\(U=7k^3-k^2/2\). The sets are chosen so that
\(\sum_{j\in S}x_j=U\) for every agent. Good \(g\) has common
weight \(w(g)\) and a correction \(\rho_S(g)\) depending on the
agent. Its value is \(3w(g)+\rho_S(g)\). The common share is \(3T\).

\begin{center}
\small
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}lccc@{}}
\toprule
Good & Number & Weight & Correction for \(S\)\\
\midrule
\(P\) & 1 & \(T-U\) & \(0\)\\
\(Q\) & 1 & \(T-kH+U\) & \(-k\)\\
\(X_j\) & \(2k\) & \(x_j\) & \(-1\) if \(j\notin S\), else \(0\)\\
\(Y_j\) & \(2k\) & \(H-x_j\) & \(1\) if \(j\in S\), else \(0\)\\
\(Z_j\) & \(2k\) & \(T-H\) & \(1\)\\
\(G\) & \(k\) & \(H\) & \(-1\)\\
\(D\) & \(n-2k-2\) & \(T\) & \(0\)\\
\bottomrule
\end{tabular}
\end{center}

Choose a divider with label set \(S\). For each \(j\in S\)
pair \(Z_j\) with a different \(G\). For \(j\notin S\) use
\(\{Z_j,X_j,Y_j\}\). Give each \(D\) its own bundle.
All \(n-2\) bundles have weight \(T\) and nonnegative correction
for every agent. In a pair the corrections cancel, and in a triple
the \(+1\) on \(Z_j\) covers any \(-1\) on \(X_j\).

Only the following two bundles can cause a loss.
\[
 B_P=\{P\}\cup\{X_j:j\in S\},\qquad
 B_Q=\{Q\}\cup\{Y_j:j\in S\}.
\]
Both have weight \(T\). For an agent with label set \(S'\), each
\(X_j\) with \(j\in S\setminus S'\) costs \(B_P\) one unit.
In \(B_Q\) only the \(|S\cap S'|\) matching \(Y_j\)'s offset the
deduction \(k\) on \(Q\). Thus both bundles are worth
\(3T-|S\setminus S'|\), exactly \(3T\) for the divider.

At least one of the two bundles avoids the prescribed good.
Give it to another agent with a copy of that good. The table gives
a minimum good value of at least \(18k^2-1>k\), enough to cover
the entire loss. Give the other bundle to the divider and assign
the first \(n-2\) bundles in any order.
\end{proof}

The original examples admit no disjoint MMS allocation. Thus one
copy is also necessary.

\clearpage
\subsection*{The examples of Feige and Grinberg}

In the examples of Feige and Grinberg~\cite[Sections~2 and~3]{shortfall},
a disjoint MMS allocation would need more recipients of one type
than are available. A single copy lets us split the first four
bundles evenly. We will see why that split leaves enough goods to
maintain the balance at the subsequent levels.

\begin{proposition}\label{prop:fg}
In the balanced goods examples of Feige and Grinberg~\cite[Theorems~2.1
and~1.1]{shortfall}, one extra copy of any prescribed positive-valued
good suffices for an MMS allocation. Here balanced means that the
group sizes differ by at most one.
\end{proposition}

\medskip
\noindent\textbf{The goods.}
We describe both families in the same notation. In the first,
\(b=2^\ell\) for an integer \(\ell\ge1\) and \(n=4b-2\).
In the second, \(n\ge14\), \(b=\lfloor(n+2)/4\rfloor\) and
\(\ell=\lceil\log_2 b\rceil\). In either case put
\[
 \Delta=n-(4b-2),\quad W=24\ell+17,\quad \mu=4W-3 .
\]
Index the two groups here by \(\tau=0,1\). Each good has a common
weight \(w\) and two deductions \(d_0,d_1\). Group \(\tau\) values
it at \(4w-d_\tau\). Feige and Grinberg prove that both shares
equal \(\mu\) and that no disjoint allocation meets them
together~\cite[Lemmas~2.2--2.3 and Section~3]{shortfall}.

At each level \(k=0,\ldots,\ell\) the main goods come in three
kinds, average \(A_k\), small \(S_k\) and large \(L_k\). Their
deductions alternate between groups. Put \(e_{\tau k}=0\) when
\(\tau\) and \(k\) have the same parity and \(e_{\tau k}=1\)
otherwise. Call the goods that complete the bundles \emph{fillers}.
\begin{center}
\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}lcc@{}}
\toprule
Good & Weight \(w\) & Deduction \(d_\tau\)\\
\midrule
\(A_k\) & \(8k+3\) & \(e_{\tau k}\)\\
\(S_k,\ L_k\) & \(8k+2,\ 8k+5\), respectively & \(1-e_{\tau k}\)\\
Top filler \(T\) & \(W-9\) & \(3\)\\
Intermediate filler \(I_k\) & \(W-9-8k-16(k+1)\) & \(2\)\\
Bottom filler \(B_k\) & \(W-9-24k\) & \(0\)\\
\bottomrule
\end{tabular}
\end{center}

\noindent\textbf{How many of each kind?}
Group the main goods into two kinds of triples of equal weight
\(24k+9\),
\[
             P_k=(A_k,A_k,A_k),\qquad Q_k=(S_k,S_k,L_k).
\]
Repeated letters stand for distinct goods. We use these triples
to track the inventory, even when we later split them. Put
\[
 c_k=2^k\quad(0\le k\le\ell-2),\qquad
 c_{\ell-1}=b-2^{\ell-1},\qquad c_\ell=0 .
\]
Thus \(c_0=1\), including when \(\ell=1\), and
\(\sum_{k=0}^{\ell-1}c_k=b-1\). In this notation Feige and Grinberg~\cite[Sections~2.1 and~3.2]{shortfall}
use the following goods.
\begin{itemize}\setlength{\itemsep}{1pt}\setlength{\topsep}{3pt}
\item At level zero there are \(T\), one \(P_0\) and one \(Q_0\).
At each \(1\le k\le\ell\) there are \(2c_{k-1}\) triples of each kind.
\item There are \(3c_k\) intermediate fillers \(I_k\) at \(0\le k<\ell\)
and \(2c_{k-1}-c_k\) bottom fillers \(B_k\) at \(1\le k\le\ell\).
\end{itemize}
Summing \(2c_{k-1}-c_k\) gives \(b\) bottom fillers. The remaining
goods are \(\Delta\) singletons worth \(\mu\) apiece to both groups
and \(3\Delta\) goods worth zero. We may leave the latter unused.

\clearpage
\begin{proof}[Proof of Proposition~\ref{prop:fg}]
First copy an \(A_0\). We will substitute the prescribed good at
the end. Use the top filler and the three level-zero intermediate
fillers to give each group two bundles.
\begin{center}
\small
\renewcommand{\arraystretch}{1.09}
\begin{tabular}{@{}clccc@{}}
\toprule
Group & Bundle & Weight & Deduction & Value to recipient\\
\midrule
\(0\)&\(T,\ A_0,\ A_0,\ A_0\)& \(W\)&\(3\)&\(\mu\)\\
\(0\)&\(I_0,\ S_0,\ S_1,\ L_1\)& \(W\)&\(3\)&\(\mu\)\\
\(1\)&\(I_0,\ A_0,\ A_1,\ A_1\)& \(W\)&\(3\)&\(\mu\)\\
\(1\)&\(I_0,\ L_0,\ S_1,\ A_1\)& \(W+1\)&\(3\)&\(\mu+4\)\\
\bottomrule
\end{tabular}
\end{center}
The first row uses all three \(A_0\)'s and the third uses the
copy. One \(S_0\) remains unused. In the last row the weight is
\(W-25+5+10+11=W+1\), and only \(S_1\) adds to the deduction
from \(I_0\). At level one we used three \(A_1\)'s, two \(S_1\)'s
and one \(L_1\). This leaves one \(P_1\) and one \(Q_1\).
For \(\ell=1\) each can already take a bottom filler.

\medskip
\noindent\textbf{How to use the intermediate fillers.}
For \(1\le k<\ell\), combine one triple at level \(k\) with two
of the same kind at level \(k+1\) and three fillers \(I_k\).
{\small
\[
\begin{array}{c@{\quad}l}
 \toprule
 \text{Triples used} & \text{Three bundles formed}\\
 \midrule
 P_k,\ P_{k+1},\ P_{k+1}
 & 3\ \text{of the form }(I_k,A_k,A_{k+1},A_{k+1})\\
 Q_k,\ Q_{k+1},\ Q_{k+1}
 & 2\ \text{of the form }(I_k,S_k,S_{k+1},L_{k+1})\\
 & 1\ \text{of the form }(I_k,L_k,S_{k+1},S_{k+1})\\
 \bottomrule
\end{array}
\]}
Each bundle weighs \(W\). Send the \(P\) bundles to the group
that deducts one on \(A_k\) and zero on \(A_{k+1}\). The other
group makes the same deductions on the \(Q\) goods at these levels.
The filler contributes a further two, giving value \(\mu\).
By contrast, \(B_k\) with either \(P_k\) or \(Q_k\) weighs \(W\)
and has deduction at most three for both groups.

\medskip
\noindent\textbf{Keeping the two groups balanced.}
We enter level \(k\), for \(1\le k\le\ell-2\), with \(c_{k-1}\)
triples of each kind. Using them all takes \(3c_k\) intermediate
fillers because \(2c_{k-1}=c_k\). It consumes \(c_k\) of the \(2c_k\)
triples of each kind at level \(k+1\). Thus we leave \(c_k\) of each
kind and have given the groups equally many bundles.

If \(\ell\ge2\), we reach level \(\ell-1\) with \(c_{\ell-2}\)
triples of each kind. Put \(s=c_{\ell-1}\le2c_{\ell-2}\). Use
\(\lfloor s/2\rfloor\) of the \(P\)'s and \(\lceil s/2\rceil\) of
the \(Q\)'s to fill the \(3s\) intermediate bundles. At level \(\ell\)
there are \(2s\) triples of each kind, enough for both choices.
The \(2c_{\ell-2}-s\) triples left at level \(\ell-1\) and the
\(2s\) left at level \(\ell\) match the bottom fillers exactly.

Each triple used at level \(\ell-1\) with intermediate fillers
gives three bundles to one group. The floor and ceiling differ
by at most one, so the two counts differ by at most three.
The \(b\) bottom bundles and the \(\Delta\) singletons can go to
either group. For \(\ell\ge2\) we have used at most
\((n-b-\Delta+3)/2\le(n-1)/2\) recipients per group since \(b\ge4\).
For \(\ell=1\) we used two of three in each group. Fill the
remaining places in any order.

\medskip
\noindent\textbf{If the good is prescribed.}
Only row three uses the copy. Its \(A_0\) is worth 11 to group~1.
Every positive good except an \(S_0\) is worth at least 11 to
that group, so substitute the prescribed copy. For an \(I_0\)
or \(A_1\) choose the originals in row three to avoid the copied
good, possible with three \(I_0\)'s and six \(A_1\)'s. If an \(S_0\)
is prescribed, use the original in row two. Replace the copied
\(A_0\) in row three by the copy of that \(S_0\) and the unused
\(S_0\). These are distinct goods worth \(8+8\) to group~1.
\end{proof}
\fi

\ifprices
\clearpage
\fancyfoot[L]{\lhtext{The AnyPrice share}}
\section{How many small budgets can be honored?}\label{app:aps}

Give the goods nonnegative prices summing to one. A budget of
\(1/r\) buys at least one bundle in any partition into \(r\) bundles.
By considering an optimal partition, an agent can therefore afford
their \(1\)-out-of-\(r\) share at \emph{every} price vector.
Can we give all agents what each can guarantee in this way?

\subsection*{The AnyPrice share}

Let \(M\ne\varnothing\). At given prices, an agent with budget
\(b\in(0,1]\) chooses a most valuable affordable bundle. The
least value this can give over all price vectors is the
\emph{AnyPrice share} of Babaioff, Ezra and Feige~\cite{aps},
\[
 \operatorname{APS}_a(b)=
 \min_{\substack{p_g\ge0\\ \sum_{g\in M}p_g=1}}\ 
 \max_{\substack{B\subseteq M\\ \sum_{g\in B}p_g\le b}} u_a(B).
\]
Applying the opening argument to a maximizing partition gives
the first inequality below. For the second take prices proportional
to \(a\)'s values. If all values vanish, both inequalities are equalities.
\[
       \mu_a^{(r)}\ \le\ \operatorname{APS}_a(1/r)
                    \ \le\ u_a(M)/r .
\]
In Corollary~\ref{cor:ordinal} both ends equal one. Hence the agents
cannot all receive their AnyPrice shares even though their budgets
sum to only \(1-h/r\).

\textbf{The question of Ezra and Garbuz.}
Fix \(0<\delta<1/2\). How small must each budget be when more
than \(\delta\) of the total is left unassigned? Let
\(c^\star(\delta)\) be the supremum of the caps \(\kappa\in[0,1]\)
such that every additive instance satisfying
\[
      \sum_{a\in N} b_a < 1-\delta,\qquad
      0<b_a\le \kappa \quad(a\in N)
\]
admits a disjoint allocation giving each \(a\) at least
\(\operatorname{APS}_a(b_a)\). Ezra and Garbuz~\cite[Theorems~1 and~4]{ezra}
proved that, for all sufficiently small \(\delta>0\),
\[
    \frac{\delta^2}{2048\log(8/\delta)}
       \ \le\ c^\star(\delta)\ \le\ 13\delta .
\]
To improve the upper bound, compare the individual budget \(1/r\)
in Corollary~\ref{cor:ordinal} with the unassigned fraction \(h/r\).
For \(h\ge1\) their ratio is \(1/h\). We can make this ratio small
by increasing the number of agents we omit.

\begin{proposition}\label{prop:agap}
As \(\delta\) tends to zero, \(c^\star(\delta)=O(\delta/\logs(1/\delta))\).
The examples can have equal budgets, two valuations and
\(\operatorname{APS}_a(1/r)=\mu_a^{(r)}=1\) for every agent.
\end{proposition}
\begin{proof}
Put \(T=\logs(1/\delta)\). For sufficiently small \(\delta\) we
have \(h=\lfloor(T-4)/1332\rfloor\ge2\). We want the smallest
budget \(1/r\) consistent with \(h/r>\delta\). Choose \(r\) to be
the largest integer strictly below \(h/\delta\). Then
\[
        r=\lceil h/\delta\rceil-1\ge h/\delta-1\ge1/\delta,
        \qquad 1332h\le T-4<\logs r-3 .
\]
Apply Corollary~\ref{cor:ordinal} with \(n=r-h\ge2\).
The budgets sum to \(n/r<1-\delta\) and every cap at least \(1/r\)
fails. Thus \(c^\star(\delta)\le 1/r\le\delta/(h-\delta)=O(\delta/T)\).
\end{proof}

\clearpage
\subsection*{What changes when we allow a fractional partition?}

One common valuation always suffices for a disjoint MMS allocation.
The AnyPrice share can be harder to meet even in that case. The
reason is that affordability can be certified by a weighted family
of bundles, which need not contain a partition.

Fix a common additive valuation \(v\). Call a bundle acceptable
if \(v(B)\ge1\), and write \(K\) for the maximum number of disjoint
acceptable bundles. Allowing fractional weights on these bundles gives
\[
 L=\max\left\{\sum_B x_B\,:\ x_B\ge0,\quad
                    \sum_{B\ni g}x_B\le1\quad(g\in M)\right\}.
\]
This is the \emph{proper} pattern linear program for bin covering,
where we try to fill as many bins as possible to at least one.
A proper pattern uses each good at most once.

Suppose \(L=r\). For an optimal solution \(x\) and any nonnegative
prices summing to one,
\[
        \sum_B x_B\sum_{g\in B}p_g
        =\sum_{g\in M}p_g\sum_{B\ni g}x_B\le1
\]
Thus the weighted average price is at most \(1/r\). At least one
acceptable bundle is affordable, so \(\operatorname{APS}(1/r)\ge1\).
This is the direction of the fractional characterization of
Babaioff, Ezra and Feige~\cite[Definition~3.1 and Proposition~3.2]{aps}
that we need. If \(K<r\), no partition into \(r\) acceptable bundles
exists, so the ordinary \(r\)-bundle share is strictly below one.

\begin{proposition}\label{prop:stronger}
For \(F(x)=\sqrt{\ln x/\ln\ln x}\) and \(\delta\) tending to zero,
\[
          \limsup_{\delta\downarrow0}
           \frac{c^\star(\delta)F(1/\delta)}{\delta}\ \le\ 8 .
\]
The bound holds even if we restrict the definition to equal budgets
and one common additive valuation with distinct rational values
arbitrarily close to \(1/3\).
\end{proposition}
\begin{proof}
Ripatti~\cite[Corollary~10]{ripatti} constructs, for every sufficiently
large integer \(r\), a bin covering instance on \(3r\) items with
\[
         L=r,\qquad r-K=\bigl(1/8+o(1)\bigr)F(3r).
\]
Use the sizes as the common values. Give \(n=r-h\) agents budgets
of \(1/r\). The strict budget condition asks for \(h>\delta r\).
To have more agents than disjoint acceptable bundles we also
need \(r-h>K\), or \(h<r-K\).

Fix \(0<\theta<1/8\) and put
\[
 r=\left\lfloor\frac{\theta F(1/\delta)}{\delta}\right\rfloor,
 \qquad h=\lfloor\delta r\rfloor+1 .
\]
We have \(h/F(1/\delta)\to\theta\) and \(F(3r)/F(1/\delta)\to1\),
since \(\ln(3r)=\ln(1/\delta)+O(\ln\ln(1/\delta))\). Hence
\((r-K)/F(1/\delta)\to1/8>\theta\). For sufficiently small
\(\delta\) both strict inequalities hold and \(n\ge2\).
Thus \(c^\star(\delta)\le1/r\). The limsup is at most \(1/\theta\)
for every such \(\theta\). Let \(\theta\) increase to \(1/8\).
\end{proof}

Now restore all \(r\) agents, with equal budgets \(1/r\). Removing
at most one bundle per extra copy leaves disjoint bundles worth
at least one, of which there can be at most \(K\). Meeting all
AnyPrice shares therefore costs at least \(r-K\) copies. The same
agents can meet their ordinary MMS without a single copy by using
a common partition. This explains why the bin covering bound alone
does not strengthen Theorem~\ref{thm:main}.
\fi

\clearpage
\fancyfoot[L]{\lhtext{References}}
\begingroup
\fontsize{9.7}{11.5}\selectfont
\raggedright

\endgroup

\begin{thebibliography}{99}
\setlength{\itemsep}{2.4pt}
\bibitem{ah}
E.~Aigner-Horev and E.~Segal-Halevi.
\refdoi{10.1016/j.ins.2021.11.059}{Envy-free matchings in bipartite graphs and their applications to fair division}.
Information Sciences 587, 164--187, 2022. Theorem numbering follows
\href{https://arxiv.org/abs/1901.09527v6}{arXiv:1901.09527v6}.

\bibitem{akrami}
H.~Akrami, S.~Barman, A.~Eden, M.~Feldman, A.~Fiat, Y.~Gal-Tzur,
S.~Rammohan and A.~Sethia.
\preprint{2502.09377v3}{Maximin-Share Fairness via Resource Augmentation}.
arXiv:2502.09377v3, 2026.

\bibitem{akramioriginal}
H.~Akrami, A.~Eden, M.~Feldman, A.~Fiat and Y.~Gal-Tzur.
\preprint{2502.09377v1}{Fair Division via Resource Augmentation}.
arXiv:2502.09377v1, 2025. Earlier version of~\cite{akrami}.

\bibitem{ag}
H.~Akrami and J.~Garg.
\refdoi{10.1137/1.9781611977912.4}{Breaking the \(3/4\) Barrier for Approximate Maximin Share}.
SODA 2024, 74--91.

\bibitem{agst}
H.~Akrami, J.~Garg, E.~Sharma and S.~Taki.
\refdoi{10.24963/ijcai.2023/276}{Simplification and Improvement of MMS Approximation}.
IJCAI 2023, 2485--2493.

\bibitem{ordinal}
H.~Akrami, J.~Garg, E.~Sharma and S.~Taki.
\refdoi{10.1145/3670865.3673544}{Improving Approximation Guarantees for Maximin Share}.
EC 2024, 198. Full version \href{https://arxiv.org/abs/2307.12916v2}{arXiv:2307.12916v2}.

\bibitem{ar}
H.~Akrami and T.~Reichert.
\preprint{2602.15566v2}{Simultaneous Ordinal Maximin Share and Envy-Based Guarantees}.
arXiv:2602.15566v2, 2026.

\ifprices
\bibitem{aps}
M.~Babaioff, T.~Ezra and U.~Feige.
\refdoi{10.1287/moor.2021.0199}{Fair-Share Allocations for Agents with Arbitrary Entitlements}.
Mathematics of Operations Research 49(4), 2180--2211, 2024. Numbering follows
\href{https://arxiv.org/abs/2103.04304v4}{arXiv:2103.04304v4}.
\fi

\bibitem{bntc}
M.~Babaioff, N.~Nisan and I.~Talgam-Cohen.
\refdoi{10.1287/moor.2020.1062}{Competitive Equilibrium with Indivisible Goods and Generic Budgets}.
Mathematics of Operations Research 46(1), 382--403, 2021.

\bibitem{brs}
S.~Barman, S.~Rammohan and A.~Sethia.
\preprint{2502.03789v2}{Exact Maximin Share Fairness via Adjusted Supply}.
arXiv:2502.03789v2, 2025.

\bibitem{bl}
S.~Bouveret and M.~Lema\^{i}tre.
\refdoi{10.1007/s10458-015-9287-3}{Characterizing conflicts in fair division of
indivisible goods using a scale of criteria}.
Autonomous Agents and Multi-Agent Systems 30(2), 259--290, 2016.

\bibitem{budish}
E.~Budish.
\refdoi{10.1086/664613}{The Combinatorial Assignment Problem:
Approximate Competitive Equilibrium from Equal Incomes}.
Journal of Political Economy 119(6), 1061--1103, 2011.

\bibitem{doron}
I.~Doron-Arad.
\preprint{2611.09447v1}{Additive \(\Omega(\logs \mathrm{OPT})\) Gap for Bin Packing with Three Items per Bin}.
arXiv:2611.09447v1, 2026.

\bibitem{epr}
F.~Eisenbrand, D.~P\'alv\"olgyi and T.~Rothvo\ss.
\refdoi{10.1137/1.9781611973082.38}{Bin Packing via Discrepancy of Permutations}.
SODA 2011, 476--481. Theorem numbering follows
\href{https://arxiv.org/abs/1007.2170v2}{arXiv:1007.2170v2}.

\bibitem{eg}
T.~Ezra and T.~Garbuz.
\preprint{2609.15085v2}{Improved Impossibility Bounds for Maximin Share Allocations}.
arXiv:2609.15085v2, 2026.

\bibitem{ezra}
T.~Ezra and T.~Garbuz.
\preprint{2609.33234v1}{Fair Share Allocations for Almost All Agents}.
arXiv:2609.33234v1, 2026.

\bibitem{few}
U.~Feige.
\preprint{2610.06125}{On MMS allocations with few items}.
arXiv:2610.06125, 2026.

\bibitem{multi}
U.~Feige.
\preprint{2506.21493v1}{From multi-allocations to allocations, with subadditive valuations}.
arXiv:2506.21493v1, 2025.

\bibitem{rmms}
U.~Feige.
\preprint{2505.19961v2}{The residual maximin share}.
arXiv:2505.19961v2, 2025.

\bibitem{fg}
U.~Feige and V.~Grinberg.
\preprint{2611.05360v1}{Almost-MMS allocations with small agent redundancy}.
arXiv:2611.05360v1, 2026.

\bibitem{fglimit}
U.~Feige and V.~Grinberg.
\preprint{2611.33051v1}{Approximate MMS allocations for large number of agents}.
arXiv:2611.33051v1, 2026.

\bibitem{shortfall}
U.~Feige and V.~Grinberg.
\preprint{2612.06238v1}{Asymptotic inapproximability bounds for MMS allocations}.
arXiv:2612.06238v1, 2026.

\bibitem{fn}
U.~Feige and A.~Norkin.
\preprint{2205.05363v1}{Improved maximin fair allocation of indivisible items to three agents}.
arXiv:2205.05363v1, 2022.

\bibitem{fst}
U.~Feige, A.~Sapir and L.~Tauber.
\refdoi{10.1007/978-3-030-94676-0_20}{A Tight Negative Example for MMS Fair Allocations}.
WINE 2021, LNCS 13112, 355--372.
Theorem numbers refer to \href{https://arxiv.org/abs/2104.04977v2}{arXiv:2104.04977v2}.

\bibitem{gafni}
Y.~Gafni, X.~Huang, R.~Lavi and I.~Talgam-Cohen.
\refdoi{10.1145/3618116}{Unified Fair Allocation of Goods and Chores via Copies}.
ACM Transactions on Economics and Computation 11(3--4), Article~10, 2023.

\bibitem{gt}
J.~Garg and S.~Taki.
\refdoi{10.1016/j.artint.2021.103547}{An improved approximation algorithm for maximin shares}.
Artificial Intelligence 300, Article 103547, 2021.

\bibitem{ghodsi}
M.~Ghodsi, M.~T.~Hajiaghayi, M.~Seddighin, S.~Seddighin and H.~Yami.
\refdoi{10.1145/3219166.3219238}{Fair Allocation of Indivisible Goods:
Improvements and Generalizations}. EC 2018, 539--556.

\bibitem{heidari}
E.~Heidari, A.~Kaviani, M.~Seddighin and A.~Shahrezaei.
\refdoi{10.1137/1.9781611978971.81}{Improved Maximin Share Guarantee for Additive Valuations}.
SODA 2026, 2239--2290.

\bibitem{hill}
T.~P. Hill.
\refdoi{10.1214/aop/1176992173}{Partitioning General Probability Measures}.
The Annals of Probability 15(2), 804--813, 1987.

\bibitem{hs}
H.~Hosseini and A.~Searns.
\refdoi{10.24963/ijcai.2021/34}{Guaranteeing Maximin Shares:
Some Agents Left Behind}. IJCAI 2021, 238--244. Numbering follows
\href{https://arxiv.org/abs/2105.09383v1}{arXiv:2105.09383v1}.

\bibitem{hosseinishah}
H.~Hosseini and N.~Shah.
\href{https://www.cs.toronto.edu/~nisarg/papers/ordinal-mms.pdf}{\emph{Settling Ordinal Maximin Shares for Goods and Chores}}.
Preprint, 2026.

\bibitem{hss}
H.~Hosseini, A.~Searns and E.~Segal-Halevi.
\refdoi{10.1613/jair.1.13317}{Ordinal Maximin Share Approximation for Goods}.
Journal of Artificial Intelligence Research 74, 353--391, 2022.

\bibitem{hz}
X.~Huang and S.~Zhou.
\preprint{2511.13056v3}{A Strongly Polynomial-Time \(7/9\)-Approximation Algorithm for
Maximin Share Allocations}. arXiv:2511.13056v3, 2026.

\bibitem{hummel}
H.~Hummel.
\refdoi{10.24963/ijcai.2023/306}{On Lower Bounds for Maximin Share Guarantees}.
IJCAI 2023, 2747--2755.

\bibitem{kpw}
D.~Kurokawa, A.~D. Procaccia and J.~Wang.
\refdoi{10.1145/3140756}{Fair Enough: Guaranteeing Approximate Maximin Shares}.
Journal of the ACM 65(2), Article~8, 2018.

\bibitem{lin}
Z.~Lin, S.~Liu, B.~Tao, X.~Wu and Y.~Zhang.
\preprint{2611.33052}{\((1-\varepsilon)\)-MMS Allocations}.
arXiv:2611.33052, 2026.

\bibitem{ma}
S.~Ma and X.~Wu.
\preprint{2610.25320v2}{MMS Allocation for Chores with Item Disposals}.
arXiv:2610.25320v2, 2026.

\bibitem{moulin90}
H.~Moulin.
\refdoi{10.1016/0047-2727(90)90003-Z}{Uniform Externalities:
Two Axioms for Fair Allocation}.
Journal of Public Economics 43(3), 305--326, 1990.

\bibitem{moulin92}
H.~Moulin.
\refdoi{10.1016/0899-8256(92)90045-T}{Welfare Bounds in the Cooperative
Production Problem}.
Games and Economic Behavior 4(3), 373--401, 1992.

\bibitem{openai}
OpenAI.
\href{https://github.com/openai/math/tree/main/preprints/Additive-hardness-and-unbounded-configuration-gaps-in-bin-packing-September-24-2026}{\emph{Additive hardness and unbounded configuration gaps in bin packing}}.
Preprint, 24 September 2026.

\bibitem{pw}
A.~D. Procaccia and J.~Wang.
\refdoi{10.1145/2600057.2602835}{Fair Enough: Guaranteeing Approximate
Maximin Shares}.
Proceedings of the 15th ACM Conference on Economics and Computation,
675--692, 2014.

\bibitem{ripatti}
A.~Ripatti.
\preprint{2612.24601v1}{Slot trees and the additive configuration gap in bin packing}.
arXiv:2612.24601v1, 2026.

\bibitem{schwerdtfeger}
C.~Schwerdtfeger.
\preprint{2607.18139v1}{1-out-of-5 Maximin-Share Allocations Always Exist for Four Agents}.
arXiv:2607.18139v1, 2026.

\bibitem{ss}
M.~Seddighin and S.~Seddighin.
\refdoi{10.1145/3736252.3742621}{Beating the Logarithmic Barrier for the Subadditive Maximin Share Problem}.
EC 2025, 764--782. See also \href{https://arxiv.org/abs/2506.05613v1}{arXiv:2506.05613v1}, Section~8.

\bibitem{sg}
P.~Shahkar and J.~Garg.
\refdoi{10.24963/ijcai.2025/452}{Improved MMS Approximations for Few Agent Types}.
IJCAI 2025, 4057--4064.

\bibitem{song}
Z.~Song.
\href{https://eprint.iacr.org/2026/2644}{\emph{Iterated-Logarithmic Additive Hardness for Bin Packing}}.
Cryptology ePrint Archive, Paper 2026/2644, 2026.

\bibitem{zhang}
Y.~Zhang.
\preprint{2608.15822}{Exact MMS Allocations under Personalized Bivalued
Valuations: Goods and Chores}. arXiv:2608.15822, 2026.
\end{thebibliography}
\end{document}